\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}

\newcommand{\metatitle}{\detokenize{A deterministic O_epsilon(m n^(5/2 + epsilon)) algorithm for weighted linear matroid parity}}
\newcommand{\thname}{Theorem}
\newcommand{\lmname}{Lemma}
\newcommand{\prname}{Proposition}
\newcommand{\crname}{Corollary}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,enumitem}
\usepackage{tikz,fancyhdr,xcolor,titlesec,needspace,xurl}
\usetikzlibrary{calc,fit,positioning,backgrounds}
\definecolor{ink}{HTML}{132F47}
\definecolor{sea}{HTML}{00675F}
\definecolor{tint}{HTML}{E1F0EF}
\definecolor{mist}{HTML}{F0F4F7}
\definecolor{rust}{HTML}{9E482B}
\definecolor{silver}{HTML}{B7C7D1}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={\metatitle},pdfauthor={Kazuki Matoya},
 pdfsubject={Minimum-weight parity bases over a field},
 pdfkeywords={linear matroid parity, matroid matching, blossoms, rectangular matrix multiplication, deterministic algorithms, Lean 4}}
\usepackage{bookmark}
\usepackage[font=small,labelfont={bf,color=ink},labelsep=period]{caption}
  \newtheoremstyle{statement}{8pt}{8pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{statement}
\newtheorem{theorem}{\thname}[section]
\newtheorem{lemma}[theorem]{\lmname}
\newtheorem{proposition}[theorem]{\prname}
\newtheorem{corollary}[theorem]{\crname}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\softO}{\widetilde O}
\DeclareMathOperator{\dist}{dist}
\newcommand{\code}[1]{\texttt{#1}}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{1.85ex plus .3ex minus .3ex}{.6em}
\newenvironment{procedure}[1]{\par\medskip\noindent
 \begin{minipage}{\linewidth}
 \color{sea}\hrule height .9pt\vspace{5pt}%
 \textsf{\bfseries #1}\par\vspace{4pt}\hrule height .35pt
 \vspace{2pt}\normalcolor\small
 \begin{enumerate}[label=\textsf{\bfseries\color{sea}\arabic*.},leftmargin=2.2em,itemsep=3pt,topsep=4pt]}
 {\end{enumerate}\vspace{3pt}\color{sea}\hrule height .6pt\end{minipage}\par\medskip}
\setlist{topsep=.45em,itemsep=.32em,parsep=0pt}
\allowdisplaybreaks[2]
\newcommand{\ExampleFigure}{%
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  vertex/.style={circle,draw=ink,fill=white,text=ink,inner sep=0pt,minimum size=5.6mm},
  rest/.style={draw=silver,line width=.75pt},
  chosen/.style={draw=sea,line width=2.2pt},
  el/.style={fill=white,inner sep=1.2pt,font=\footnotesize}]
\foreach \i in {0,1}{
\begin{scope}[xshift=\i*7.25cm]
 \draw[rounded corners=5pt,draw=silver] (-3.3,-1.94) rectangle (3.3,1.84);
 \node[font=\small\sffamily\bfseries,text=ink] at (0,1.46)
  {\ifnum\i=0 Keeping $A$
   \else Exchanging $A$\fi};
 \node[vertex] (a) at (-1.75,.75) {$1$};
 \node[vertex] (b) at (1.75,.75) {$2$};
 \node[vertex] (c) at (-1.75,-.83) {$3$};
 \node[vertex] (d) at (1.75,-.83) {$4$};
 \ifnum\i=0
   \tikzset{hor/.style={chosen},vert/.style={rest}}
 \else
   \tikzset{hor/.style={rest},vert/.style={chosen}}
 \fi
 \draw[hor] (a)--node[el] {$A\ (-5)$}(b);
 \draw[hor] (c)--node[el] {$C\ (4)$}(d);
 \draw[vert] (a)--node[el,left=2pt] {$B\ (-4)$}(c);
 \draw[vert] (b)--node[el,right=2pt] {$D\ (1)$}(d);
 \node[text=sea] at (0,-1.52)
  {\ifnum\i=0 $-5+4=-1$\else $-4+1=\mathbf{-3}$\fi};
\end{scope}}
\end{tikzpicture}
\caption{Heavy edges are the selected pairs. The exchange along
$3,1,2,4$ adds $B,D$ and removes $A$, at incremental cost $2$.}
\label{fig:example}
\end{figure}}

\newcommand{\RingsFigure}{%
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 pt/.style={circle,draw=ink,fill=white,text=ink,inner sep=.5pt,minimum size=6.6mm},
 tip/.style={pt,draw=sea,fill=tint},
 stop/.style={pt,draw=rust,fill=rust!9,text=rust,line width=1pt},
 link/.style={draw=ink,line width=.9pt},leg/.style={draw=sea,line width=1.35pt,dashed},
 box/.style={draw=silver,fill=mist,rounded corners=6pt}]
\foreach \i in {0,1}{
\begin{scope}[xshift=\i*7.25cm]
 \node[font=\sffamily\bfseries,text=ink] at (0,2.58)
  {\ifnum\i=0 (S) Simple
   \else (F) Forked\fi};
 \draw[box] (-2.52,-1.91) rectangle (-1.32,.21);
 \draw[box] (1.32,-1.91) rectangle (2.52,.21);
 \node[tip] (t) at (0,1.94) {$t$};
 \node[pt] (b) at (-1.92,-1.41) {$b_1$};
 \node[pt] (a2) at (1.92,-1.41) {$a_2$};
 \node[pt] (b2) at (1.92,-.27) {$b_2$};
 \ifnum\i=0
    \node[stop] (a) at (-1.92,-.27) {$a_1$};
    \draw[link] (t) -- (a);
    \draw[link] (t) -- (b2);
 \else
    \node[pt] (a) at (-1.92,-.27) {$a_1$};
    \draw[box] (-1.5,.29) rectangle (1.5,1.42);
    \node[stop] (d) at (0,.87) {$d_0$};
    \node[pt] (A) at (-1,.87) {$A$};
    \node[pt] (B) at (1,.87) {$B$};
    \draw[link] (t)--(d);
    \draw[leg] (d)--(A);
    \draw[leg] (d)--(B);
    \draw[link] (A)--(a);
    \draw[link] (B)--(b2);
 \fi
 \draw[leg] (a)--(b);
 \draw[leg] (a2)--(b2);
 \draw[link] (b)--(a2);
\end{scope}}
\end{tikzpicture}
\caption{Solid edges are tight links. Dashed edges are legs inside
the shaded children. Site $a_1$ on the left and site $d_0$ on
the right are blocked. In the fork, either $A$ or $B$ can be
taken from $d_0$.}
\label{fig:rings}
\end{figure}}

\newcommand{\RenewFigure}{%
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.6cm,y=1cm,font=\small,
 pt/.style={circle,draw=ink,fill=white,text=ink,inner sep=.5pt,minimum size=7.6mm},
 tip/.style={pt,draw=sea,fill=tint},stop/.style={pt,draw=rust,fill=rust!9,
 text=rust,line width=1.05pt},link/.style={draw=ink,line width=1pt},
 leg/.style={draw=sea,line width=1.3pt,dashed},
 box/.style={draw=silver,fill=mist,rounded corners=6pt},
 rowname/.style={font=\sffamily\small\bfseries,anchor=east,text=ink}]
\foreach \i in {0,1}{
 \begin{scope}[yshift=-1.5cm*\i]
  \foreach \a in {1,3,5}
    {\draw[box] (\a-.36,-.54) rectangle (\a+1.36,.54);}
  \ifnum\i=0
   \node[rowname] at (-.47,0) {Before};
   \node[tip] (s0) at (0,0) {$t_H$};
   \node[stop] (s1) at (1,0) {$a_1$};
   \node[pt] (s2) at (2,0) {$b_1$};
   \node[pt] (s3) at (3,0) {$a_2$};
   \node[pt] (s4) at (4,0) {$b_2$};
   \node[pt] (s5) at (5,0) {$a_3$};
   \node[pt] (s6) at (6,0) {$b_3$};
   \node[tip] (s7) at (7,0) {$t_H$};
   \node[text=sea,font=\footnotesize] at (4,.81) {$x=b_2$};
  \else
   \node[rowname] at (-.47,0) {After};
   \node[tip] (s0) at (0,0) {$T_H$};
   \node[stop] (s1) at (1,0) {$b_2'$};
   \node[pt] (s2) at (2,0) {$a_2'$};
   \node[pt] (s3) at (3,0) {$b_1'$};
   \node[pt] (s4) at (4,0) {$a_1'$};
   \node[pt] (s5) at (5,0) {$b_3$};
   \node[pt] (s6) at (6,0) {$a_3$};
   \node[tip] (s7) at (7,0) {$T_H$};
   \node[text=sea,font=\footnotesize] at (4,-.82) {$z_H=a_1'$};
  \fi
  \foreach \a/\b in {0/1,2/3,4/5,6/7}{\draw[link] (s\a)--(s\b);}
  \foreach \a/\b in {1/2,3/4,5/6}{\draw[leg] (s\a)--(s\b);}
 \end{scope}}
\end{tikzpicture}
\caption{Renewal of a simple ring with three children, exiting at $x=b_2$.
The two ends of each row denote the same tip. The blocked site
moves from $a_1$ to $b_2'$. Solid edges are tight links and
dashed edges inside the boxes are legs.}
\label{fig:renew}
\end{figure}}

\newcommand{\MSTitle}{A Deterministic $O_\varepsilon(mn^{5/2+\varepsilon})$ Algorithm for Weighted Linear Matroid Parity}
\newcommand{\MSPaperTitle}{A Deterministic O\string_epsilon(m n\string^(5/2+epsilon)) Algorithm for Weighted Linear Matroid Parity}
\newcommand{\MSDisplayTitle}{A Deterministic $O_\varepsilon(mn^{5/2+\varepsilon})$ Algorithm for\\Weighted Linear Matroid Parity}
\newcommand{\MSShortTitle}{Weighted Linear Matroid Parity}
\newcommand{\MSRecord}{Hexagon 2612.13268}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.13268}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.13268v2}{v2}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSMain}{thm:arith}
\newcommand{\MSProofSection}{sec:scope}
\newcommand{\MSProofURL}{https://github.com/tomabou/math/tree/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/weighted-linear-matroid-parity}
\newcommand{\MSProofID}{a9c74f3ff31b}
\newcommand{\MSDeclaration}{WeightedLinearMatroidParity.timeBound}
\newcommand{\MSProofFile}{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/weighted-linear-matroid-parity/Lean/PortEpochWeightedParityMain.lean\#L9}
\newcommand{\MSTextWidth}{156mm}

\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\begin{document}
\maketitle
\begin{abstract}
The columns of a full-row-rank $m\times n$ matrix come in weighted pairs. We seek a basis of minimum total weight without splitting any pair. For $m>0$ and fixed $\varepsilon>0$, our deterministic algorithm finds an optimal basis or reports infeasibility in $O_\varepsilon(mn^{5/2+\varepsilon})$ arithmetic RAM instructions over any field. Compared with Iwata and Kobayashi's $O(mn^3)$ field operations, the exponent of the column count $n$ falls from $3$ to $5/2+\varepsilon$ for $\varepsilon<1/2$. Weights can be real numbers or, more generally, elements of a linearly ordered abelian group with exact halving and a positive unit. We store pending updates as pairs of vectors, then apply a whole batch in one rectangular matrix product. Lean 4 verifies correctness and the arithmetic RAM instruction bound.
\end{abstract}
\MSGuide{See Figure~\ref{fig:example} for the exchange, Theorem~\ref{thm:word} for the word RAM and Section~\ref{sec:scope} for both Lean developments.}

\section{Introduction}\label{sec:intro}

A graph edge $ij$ can be written as a pair of unit vectors
$(e_i,e_j)$. A matching is then a collection of pairs whose
vectors are jointly independent. A perfect matching uses a basis.
More generally, take a matrix $A$ over a field $F$, with $m$
independent rows and $n=2g$ columns partitioned into $g$ pairs.
For a set $J$ of pairs let $V(J)$ denote its columns. Given one
cost $w_e$ per pair, the problem is to find
\begin{equation}\label{eq:problem}
       \min_{J}\ \sum_{e\in J} w_e
       \quad\text{subject to}\quad
       2|J|=m,\quad A_{:,V(J)}\text{ nonsingular},
\end{equation}
or decide that no such $J$ exists. Full row rank supplies an
ordinary basis but says nothing about whether its columns can
be taken in pairs. For example the two pairs $(e_1,e_1)$ and
$(e_2,e_2)$ span a plane, yet neither is a basis.

The difficulty already differs from graph matching in a small
example. Over any field the array
$\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)$
admits two perfect matchings in its support, and its determinant
vanishes. In a basis exchange the entries of such an array are
actual coefficients. A search that just identifies an alternating
sequence of nonzero entries can therefore suggest a dependent
set. We must both find an exchange that survives cancellation
and leave the next search a valid basis representation.

\subsection{Results and computational models}

\begin{theorem}[Arithmetic RAM]\label{thm:arith}
Fix $\eps>0$. There is one deterministic finite program which,
for every full-row-rank input in \eqref{eq:problem} with
$0<m\le n$, returns a minimum-weight paired basis or correctly
reports infeasibility in
\[
                   O_\eps(mn^{5/2+\eps})
\]
arithmetic RAM instructions. The field may have any characteristic.
Prices may belong to any linearly ordered abelian group equipped
with a positive unit and exact halving.
\end{theorem}
Field arithmetic, inversion of nonzero elements, equality,
price addition, negation, comparison and halving, and elementary
indexed memory and control instructions have unit cost. The
positive unit is any distinguished positive group element.
Only prices are halved. In particular the theorem applies to
rational prices and matrices over a field of characteristic two.
It gives no bound on the bit cost of intermediate field elements
over $\mathbb Q$.

\begin{theorem}[Word RAM]\label{thm:word}
Fix a finite field $F$, an integer $d\ge0$ and $\eps>0$.
For signed integer weights satisfying $|w_e|\le(n+2)^d$,
problem~\eqref{eq:problem} admits a deterministic algorithm on
a RAM with $\Theta_{F,d,\eps}(\log(n+2))$-bit words taking
\[
        O_{F,d,\eps}\bigl(\max(1,m)\max(1,n)^{5/2+\eps}\bigr)
\]
instructions, including input accesses and output.
\end{theorem}
We use loads, stores, branches, comparison, addition, subtraction,
multiplication and shifts on integers that fit, and a fixed
encoding of $F$. There is no unit-cost comparison of arbitrarily
long auxiliary labels. Neither theorem needs a supplied basis.
Odd $m$ is immediately infeasible. For $m=0$ the empty selection
is optimal. Throughout, $n$ is the number of \emph{columns}, so there are $n/2$ pairs.
For $m=\Theta(n)$ the time bound reads $O(n^{7/2+\eps})$
with the corresponding parameter dependence. The program and its
constant may depend on $\eps$. Neither theorem asserts the endpoint
$\eps=0$.

\subsection{Related work}\label{sec:related}

\paragraph{From matching to linear representations.}
Matroid parity, also called matroid matching, unifies matching
and matroid intersection~\cite{Lawler,Applications}. For the
latter, given columns $a_e,b_e$ for the same element in two
representations over a common field, pair $(a_e,0)$ with
$(0,b_e)$. A collection is independent precisely when it is
independent in both representations. In general matroids an
independence oracle can require exponentially many calls even for
the unweighted problem~\cite{Applications,JK}. The linear
representation changes what an algorithm can observe.
Lov\'asz gave a min--max theorem and a polynomial algorithm
for the represented case~\cite{Applications,Lovasz}.
Gabow and Stallmann~\cite{GS} made augmenting paths effective
by working with basis coordinates. Their running time with
fast matrix multiplication is $O(nm^\omega)$, writing $\omega$
for an admissible square multiplication exponent. Orlin and Vande Vate~\cite{OV}
and Orlin~\cite{Orlin} developed an approach via a sequence of
matroid intersections. Geelen and Iwata~\cite{GI} studied
matching through mixed skew-symmetric matrices.

\paragraph{Weights and integrality.}
The skew-symmetric matrix formulation of Lov\'asz~\cite{Det}
assigns an indeterminate to each pair. The corresponding
coefficient is $a_e b_e^{\mathsf T}-b_e a_e^{\mathsf T}$.
Substituting random values turns a question about a symbolic
matrix into a numerical rank computation. For unweighted inputs
and a sufficiently large sampling field Cheung, Lau and
Leung~\cite{CLL} obtain $O(nm^{\omega-1})$ randomized time.
Encoding integer weights by additional polynomial degrees gives
randomized pseudopolynomial algorithms for the weighted problem,
due to Camerini, Galbiati and Maffioli~\cite{CGM} and Cheung,
Lau and Leung~\cite{CLL}. In this approach large gaps between
weights can be expensive even if comparison is cheap.
The fractional matching polytope of Vande Vate~\cite{VV}
offers another approach. Gijswijt and Pap~\cite{GP} gave an
algorithm for weighted fractional matching. Oki and Soma~\cite{OS}
connected fractional linear parity to noncommutative rank.
Half-integrality permits a fractional optimum. For example
half of each edge of a triangle has total size $3/2$, whereas
an integral matching has size at most one.

\paragraph{The direct weighted comparison.}
Iwata~\cite{Iw13} and Pap~\cite{Pap} independently announced
deterministic polynomial algorithms for the integral weighted
problem in 2013. Iwata and Kobayashi~\cite{IK} developed a
primal--dual search with the matrix transformations of the
augmenting-path approach. Theorem~11.1 of their
preprint~\cite{IKpre} gives $O(mn^3)$ arithmetic operations
over the representation field, including the infeasibility test.
They also treat the finite-field and rational cases separately.
Their positive cut lengths, tip and bud indices and tight exchanges
are the starting point of the present search.

The analysis in Section~11 of~\cite{IKpre} identifies two costs.
During one augmentation there can be $O(n)$ searches and dual
updates, each charged $O(n^2)$. Updating the matrix and its
support after the augmentation also has a cubic bound. Both
costs must be addressed to reduce the overall exponent.
For an application in which weights carry genuine distance
information, Yamaguchi~\cite{Yam} reduces shortest disjoint
$S$-paths to weighted linear matroid parity.

\paragraph{Nearby faster bounds.}
Hamada and Iwata~\cite[Theorem 1.1]{HI} find shortest
augmenting paths for the unweighted problem, obtaining
$O(nm^2\log m)$ time and $O(nm^2)$ with fast matrix
multiplication. Matoya~\cite{UMP} groups exchanges of the same
shortest length, giving
$O_{F,\eps}(n(m^{3/2+\eps}+\sqrt m\log(n+2)))$ over an arbitrary
field, and $O_{F,\eps}(nm^{3/2+\eps})$ over a fixed finite field.
In a weighted search a tight exchange can be long even when
a much shorter exchange exists in the full support. Here we
allow a separate search for every gain of one whole pair.
For the special case of weighted linear matroid intersection,
a scaling algorithm with batched exchange tests gives a
deterministic word bound of $O_{F,d,\eps}(nm^{3/2+\eps})$
when $m,n$ denote the common rank and ground-set size~\cite{WMI}.
That reduction into parity has a prescribed two-summand structure.
Weighted linear delta-matroid intersection also supports a
primal--dual blossom formulation~\cite{LDMI}. We exploit the
specific one-matrix pair structure in \eqref{eq:problem}.

\begin{table}[t]
\centering\small
\caption{Selected bounds in common dimension notation.
The first two rows concern maximum cardinality. The last three
return a minimum-weight paired basis or detect infeasibility.}
\label{tab:bounds}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xll@{}}
\toprule
Algorithm & Setting & Bound for $m>0$\\
\midrule
Hamada--Iwata~\cite{HI} & unweighted, fast products & $O(nm^2)$\\
Matoya~\cite{UMP} & unweighted, fixed finite $F$ &
$O_{F,\eps}(nm^{3/2+\eps})$\\
\midrule
Iwata--Kobayashi~\cite{IKpre} & weighted, field operations & $O(mn^3)$\\
Theorem~\ref{thm:arith} & weighted, arithmetic RAM & $O_\eps(mn^{5/2+\eps})$\\
Theorem~\ref{thm:word} & bounded integers, fixed finite $F$ &
$O_{F,d,\eps}(mn^{5/2+\eps})$\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Where the saving enters.}
For each augmentation we bound the number of entry probes by
$O(n^2)$, including failed tests in matrices whose support changes.
We distinguish repeated projections sharing a donor from the
$O(n)$ genuinely new low-rank terms. This distinction permits a
square-root batch size and uses precisely the rectangular regime
$\omega_F(1,\tfrac12,1)=2$ of
\cite{Uz,AVZ,OAI}. The proof also accounts for exact tie breaking
in the word model. For $\eps<1/2$ the exponent of $n$ is smaller
than in the $O(mn^3)$ arithmetic analysis. The different cost
models in Table~\ref{tab:bounds} matter when interpreting this
comparison.

Section~\ref{sec:overview} can be read independently of the proofs.
Sections~\ref{sec:state}--\ref{sec:renew} establish the search
and exchange rules. Sections~\ref{sec:cost} and~\ref{sec:word}
prove the two bounds. Section~\ref{sec:scope} records a reduction
to \eqref{eq:problem} and the precise relation to the accompanying
Lean developments.
\section{Concepts and overview}\label{sec:overview}

\subsection{Why the cheapest pair can leave the basis}

Consider the following instance over $\mathbb F_3$, where the
integers in the last row are ordinary costs. The pairs appear in
the order $A,B,C,D$.
\[
\begin{array}{c|cc|cc|cc|cc}
       &\multicolumn{2}{c|}{A}&\multicolumn{2}{c|}{B}
       &\multicolumn{2}{c|}{C}&\multicolumn{2}{c}{D}\\ \hline
 1 &1&0&1&0&0&0&0&0\\
 2 &0&1&0&0&0&0&1&0\\
 3 &0&0&0&1&1&0&0&0\\
 4 &0&0&0&0&0&1&0&1\\ \hline
 w&\multicolumn{2}{c|}{-5}&\multicolumn{2}{c|}{-4}
       &\multicolumn{2}{c|}{4}&\multicolumn{2}{c}{1}
\end{array}
\]
The only paired bases are $A,C$ of cost $-1$ and $B,D$ of cost
$-3$. The cheapest individual pair $A$ belongs to the worse one.
In Figure~\ref{fig:example} every column is a coordinate vector,
so we can draw the entire exchange as a graph.

\ExampleFigure

Start with one temporary basis column at each of $1,2,3,4$.
The first augmentation takes $A$, retiring the temporary
columns at $1,2$. The next search starts at $3,4$. One way to
finish is to add $C$ for $4$. Another is to enter through $B$,
leave $A$ and add $D$. The latter change costs
$-4-(-5)+1=2$. It gains one pair, just as adding $C$ would,
but saves two units.

The search clock explains the choice. Measure primary time $t$
from the common initial price of the temporary columns. Each such
column has price $-t$. Each pair starts with half its cost at
each end. A nonzero entry in this example becomes usable when
the two prices sum to zero. The first augmentation takes $A$ at $t=-5/2$,
negating its endpoint prices to $5/2$.

The branch from $3$ enters $B$ at $t=-2$. From then on the
entry price rises at unit rate and the exit price falls at unit
rate, so the price at the other end of $B$ is $-4-t$.
It meets $A$ when $-4-t+5/2=0$, at $t=-3/2$. The exit from
$A$ now has price $5/2-(t+3/2)=1-t$. The branch from $4$
enters $D$ at $t=1/2$ and its exit also has price $1-t$.
The two exits meet at $t=1$. Adding $C$ directly would have
to wait until $t=2$. Auxiliary labels settle ties within
a primary time and preserve this strict comparison.

\subsection{The information on which the algorithm acts}

\paragraph{An ordinary basis that is always available.}
The temporary columns are called roots. Every augmentation
removes two of them. A different set of extra columns, taken
in expensive pairs, ensures that the enlarged problem always
has a feasible completion. At the end a remaining expensive
pair certifies infeasibility of the input. The distinction lets
us use a progress argument even on a negative instance.

\paragraph{A price for an obstruction.}
Before any contraction, a nonzero entry of the basis coordinates
permits a single exchange. Contractions extend this matrix by
auxiliary rows and columns. The search uses a nonzero entry when
its two endpoint prices exactly pay for the cuts it crosses.
Such an entry is called tight. When two branches of the same tree
meet, they describe an obstruction to simply continuing the
search. Contract the affected part into a blossom. One new
matrix row and column remember how to pass through it. The
blossom also has a nonnegative price, the length of an edge of
a tree. A search that enters from the opposite direction can
spend that price and reopen the blossom when it reaches zero.

This accounting explains why the answer is optimal. Compare
the final basis to any competitor. Their difference gives
a nonsingular exchange minor. One nonzero determinant term
pairs up the sites of this minor. Each blossom encloses an odd
number of them, so some matched entry must pay for that cut.
After canceling these payments the competitor's cost is at
least the returned cost.

\paragraph{Why the matrix still matters.}
When branches from two different roots meet, the algorithm
retraces their passages through the blossoms. Each passage
chooses whole pairs. An auxiliary label on each pair makes
the exits of a blossom distinguishable by price. The internal
structure is a chain closed at a tip, sometimes with a fork
at one child. It records which links must survive a matrix
pivot. On the two outer branches, the tight entries on the
selected sites have only one perfect matching. These facts
supply pivots that cannot cancel, including over $\mathbb F_2$.
The next search can reuse the nested blossoms.

\begin{procedure}{From one augmentation to the next}
\item Start one tree at each remaining root. On first reaching
one end of a pair, continue from the other.
A blossom has a similar rule with several possible exits.
\item Use tight links to extend the trees. At a meeting in
one tree, contract the obstruction or clear a redundant link.
At a meeting of two trees, go to step 4.
\item When the trees cannot grow, advance the clock until
a new link becomes tight or a blossom runs out of price.
Open any expiring blossom first, then return to step 2.
\item Trace the two branches back to their roots. Exchange
whole pairs, remove both roots and rebuild the passages through
the affected blossoms. Repeat until no roots remain.
\end{procedure}

\subsection{Where the exponent comes from}

To avoid a full matrix scan at every search event, we have
to predict which cells will matter. To avoid spending cubic
time on the exchange itself, we also need to change those
cells cheaply. These are the two costs in the comparison of
Section~\ref{sec:related}.

Imagine updating an $n$ by $n$ table by an outer product every
time a blossom changes. Even $n$ changes would cost $n^3$ per
augmentation. Instead, keep each new outer product as two
vectors. With at most $b$ pending terms a query inspects one
old cell and computes a dot product of length at most $b$.
After $b$ insertions one rectangular product incorporates the
entire batch. Three facts make this useful.

\begin{enumerate}
\item \textbf{Probe entries in time order.} For each sending
site, potential partners can be sorted by the time when they
would become tight. Try them in this order and stop at the first
actual link. A failed probe that the clock passes can no longer
have a positive waiting time while the source keeps sending.
This pays for the zeros even when the matrix later changes.
\item \textbf{Identify a repeated donor.} The search clears
certain entries before moving its clock. It may do so many times
for the same unit. The target rows can all refer back to one
donor, with one accumulated coefficient per target. Only when
this arrangement ends do we need to turn it into ordinary
outer products.
\item \textbf{Balance reads and rebuilds.} There are $O(n^2)$
probes and $O(n)$ new outer products per augmentation. Up to
logarithmic factors the two costs are
\[
  \underbrace{n^2 b}_{\text{individual reads}}
      \qquad\text{and}\qquad
  \underbrace{(1+n/b)\,R(n,b)}_{\text{rectangular products}},
\]
where $R(n,b)$ multiplies an $n\times b$ matrix by a $b\times n$
matrix. At $b\asymp\sqrt n$ the multiplication costs
$O_\eta(n^{2+\eta})$ for any fixed $\eta>0$. Both terms now fit
within $O_\eps(n^{5/2+\eps})$ for a suitable $\eta<\eps$.
There are $m/2$ augmentations in even rank.
\end{enumerate}

The word bound needs a second use of the square root. A tie may
depend on the last place at which two long labels differ. Split
the label into blocks of about $\sqrt n$ coordinates. For each
block store inner products of a small collection of vectors.
The squared norm of a difference tells us exactly which blocks
are zero. We check at most $\sqrt n$ blocks up to constants,
then read at most one block in detail. Section~\ref{sec:word}
explains how to maintain this information cheaply, even when a
clock step changes many prices at once.

\subsection{How the proof fits together}\label{sec:guide}

Two invariants govern the search. First, the matrix represents
the possible bases of the original columns together with the
remaining auxiliary columns. A determinant test expresses this
invariant. Second, each nonzero entry meets a price inequality.
The inequality is allowed to be strict. This matters because
many entries created by a pivot are irrelevant to the current
search, yet can participate in a later one.

To see the connection, consider a single exchange with no
blossoms. If a basis column $i$ can be replaced by $j$, their
matrix entry is nonzero. The price test gives $p_i+p_j\ge0$.
A whole pair contributes its cost if added and the negative
of its cost if removed. Summing over the entries of a matching
therefore compares two paired bases. A blossom adds both a
charge for crossing its boundary and a pair of dummy indices.
The parity of the interior makes these two changes cancel
in the comparison. The main work is preserving both invariants
through all the changes of the search.

\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\toprule
Notation & What to keep track of & Reference\\
\midrule
$c_e,\sigma_e,\tau$ & Refined costs, signs and signed sums & \eqref{eq:tag}\\
$B,B^\circ,R$ & The basis, its complete lines and remaining roots & \S\ref{sec:matrix}\\
$M,D$ & The exchange matrix and all dummy sites & \eqref{eq:minor}\\
$t_H,d_H,q_H$ & Tip, bud and length of a blossom & \S\ref{sec:tree}\\
$p_i,h_K(i)$ & Price and height measured at a tree node & \eqref{eq:height}\\
$P_H,S(x)$ & Available ports and the lines on a route & \S\ref{sec:rings}\\
$T,\gamma_i$ & Global time and a sender's constant key & \eqref{eq:key}\\
$T_H,D_H$ & The two fresh indices for renewal & \eqref{eq:newprices}\\
$N,b$ & Matrix capacity and batch width & \S\ref{sec:buffer}\\
\bottomrule
\end{tabularx}
\end{center}

For the algebra of the exchange, read the minor test,
Lemma~\ref{lem:local} and Proposition~\ref{prop:exchange} together.
For the running time, the key combinatorial bounds are
Lemma~\ref{lem:count} on changes of the search and
Lemma~\ref{lem:probes} on unsuccessful probes. These are
separate counts. A single change can affect many matrix entries.
\section{The matrix and the optimality argument}\label{sec:state}

From now on $m$ is even and positive. All order comparisons are
exact. A \emph{line} is one of the prescribed pairs, and a
\emph{site} is an individual matrix index. Real sites represent
columns, including auxiliary input columns. Dummy sites will be
used only inside the algorithm.

\subsection{Two sets of extra columns}\label{sec:labels}

Write $u>0$ for the price unit and $L_0=\sum_i|w_i|$. Adjoin a copy
of $I_m$, with consecutive columns paired and each line of cost
$2L_0+u$. These \emph{penalty lines} give a paired basis, and any
basis using one costs at least $L_0+u$. Any all-original paired
basis costs at most $L_0$. Call the original and penalty lines
together the ordinary lines. In addition, adjoin a second copy of
$I_m$ as $m$ individual \emph{roots}. These constitute the initial
basis. They will leave two at a time and cannot return.

We refine costs by auxiliary labels. For the moment append to
each price a vector of dyadic rational coordinates ordered
lexicographically, with the highest numbered coordinate most
significant. Compare the original component first. Use different
coordinate unit vectors for all ordinary lines and roots. Write
$c_e$ for a refined line cost, and $b_r$ for the label of root
$r$, with common primary value $u+\sum_e|c_e^{\rm prim}|$.
For a set $S$ of lines put $c(S)=\sum_{e\in S}c_e$.
At any time a whole line has sign $\sigma_e=-1$ in the basis
and $+1$ outside it. During one search these signs are fixed. Write
\begin{equation}\label{eq:tag}
       \tau(S)=\sum_{e\in S}\sigma_e c_e .
\end{equation}
In the auxiliary coordinates the signs in this sum are known,
and the support is exactly $S$. We use this fact also for sums
of a few such labels, counting multiplicities.

For the arithmetic model we can instead use one extra price
component, assigning label $32^i u$ to position $i$. We require
only the following equality test in the proofs. After common
terms have been canceled, a relation with integer coefficients
in $[-31,31]$ on these labels forces every coefficient to vanish.
Indeed all lower terms have magnitude at most $(32^i-1)u$
at the highest nonzero position $i$. This works in any of the
price groups of Theorem~\ref{thm:arith}. We will track which
relations use this test. In particular we need no bound on the
coefficients in an arbitrary stored price to \emph{compare} two
such scalars using the arithmetic model.

\subsection{An exchange matrix}\label{sec:matrix}

We use an alternating matrix $M$, meaning $M^{\mathsf T}=-M$
and zero diagonal, with entries only between two sides. It is a
convenient way to refer to either orientation of a rectangular
array. For the real sites the row side is the current ordinary
column basis $B$ and the column side is its complement. The basis
consists of complete lines $B^\circ$ and the remaining roots $R$.
Let $D$ contain all current dummy sites. With $M[I]$ denoting a
principal submatrix, the representation condition is
\begin{equation}\label{eq:minor}
 M[(B\mathbin{\triangle} C)\cup D]\ \text{is nonsingular}
   \quad\Longleftrightarrow\quad C\ \text{is a column basis}.
\end{equation}
It holds for every subset $C$ of the remaining real sites.
Initially $D$ is empty and the rectangular array is the padded
input in the identity basis. In general for basis coordinates
$K=A_B^{-1}A_{\bar B}$, the determinant test for $C$ reduces
by the common basis columns to the block $K[B\setminus C,C\setminus B]$.
The alternating array with this off-diagonal block is nonsingular
exactly when the block is square and invertible. This also covers
empty blocks, and proves the initial condition.

We record the matrix operations we will use.
\begin{enumerate}[label=(\roman*)]
\item Adding a multiple of a dummy index to another index on
the same side means making the addition to the row and to the
column. This preserves all tests containing the donor by an
invertible change on the tested indices. We call this a shear.
\item Eliminating a dummy pair with invertible principal block
$Q$ replaces the complement $E$ in
$\left(\begin{smallmatrix}Q&U\\V&E\end{smallmatrix}\right)$
by $E-VQ^{-1}U$. Block elimination proves preservation of
every test containing the pair. The reverse operation adds a pair.
\item On a nonsingular principal block indexed by $P$ use the
principal pivot transform
\begin{equation}\label{eq:ppt}
     M*P=
    \begin{pmatrix}Q^{-1}&-Q^{-1}U\\ VQ^{-1}&E-VQ^{-1}U\end{pmatrix}.
\end{equation}
This exchanges input and output variables on $P$ in $y=Mx$.
Consequently
\begin{equation}\label{eq:pptminor}
        (M*P)[I]\ \text{is nonsingular}
       \quad\Longleftrightarrow\quad
        M[I\mathbin{\triangle}P]\ \text{is nonsingular}.
\end{equation}
Indeed singularity on a set $J$ means there is a nonzero
solution $(x,y)$ with $x$ zero off $J$ and $y$ zero on $J$.
The exchange toggles these conditions on exactly $P$.
Successive pivots on disjoint sets equal the pivot on their
union by the same variable exchange. On a two-site link the
transform preserves alternation and switches the two sides of
these sites, directly by \eqref{eq:ppt}.
\end{enumerate}
All identities hold in characteristic two.

\subsection{The tree of cuts and its prices}\label{sec:tree}

The inclusion tree has a top node $o$ and one node $H$ for
each contraction, called a blossom. The edge from $H$ to its
parent has length $q_H\ge0$. Roots are at $o$. Each ordinary
line has both sites at a single node. Each $H$ contributes a
dummy pair on opposite sides, the \emph{tip} $t_H$ at $H$ and
the \emph{bud} $d_H$ at its parent. The \emph{interior} of $H$
is the subtree rooted at $H$, containing $t_H$ and excluding
$d_H$. Its block is the interior together with $d_H$.
A gate is this pair of dummy sites. We require
\begin{equation}\label{eq:gate}
 M_{t_H d_H}\ne0,\qquad
 \begin{cases}
 t_H\text{ has no exterior neighbor except }d_H,\\
 d_H\text{ has no interior neighbor except }t_H.
 \end{cases}
\end{equation}
Here neighbors have a nonzero matrix entry. In particular $M[D]$
is nonsingular. The tip of an innermost remaining cut has just
its bud as a neighbor among remaining dummies, so expanding in
its row and column removes that pair with a nonzero factor.

Write $\dist$ for tree distance, identifying a site with its
location when taking distances. A single global time $T$ starts
at zero. Site prices satisfy
\begin{align}
 p_r&=b_r-T &&(r\in R),\notag\\
 p_i+p_j&=\sigma_e c_e &&(e=\{i,j\}\text{ an ordinary line}),\notag\\
 p_{t_H}+p_{d_H}&=q_H &&(H\text{ a blossom}),\label{eq:dual}\\
 p_i+p_j&\ge\dist(i,j) &&(M_{ij}\ne0).\notag
\end{align}
The last inequality defines slack by subtracting its right-hand
side. A \emph{link} will mean a nonzero entry. It is \emph{tight}
at zero slack. For any node $K$ put
\begin{equation}\label{eq:height}
          h_K(i)=p_i-\dist(i,K),\qquad h(i)=h_o(i).
\end{equation}
When the path from $i$ to $j$ passes through $K$, the slack
is $h_K(i)+h_K(j)$. At the start there are no cuts, and each
site of line $e$ gets $c_e/2$. Every link goes from a root to
an ordinary site. The choice of $b_r$ makes its slack positive.

\begin{lemma}[Comparison with a paired basis]\label{lem:compare}
For any paired basis $J$ on the ordinary lines,
\begin{equation}\label{eq:comparison}
               0\le c(J)-c(B^\circ)+\sum_{r\in R}(b_r-T).
\end{equation}
Thus if $R=\varnothing$ the current paired basis is optimal.
If $R\ne\varnothing$, the same basis and remaining roots cannot
obey \eqref{eq:dual} for arbitrarily large $T$.
\end{lemma}
\begin{proof}
Use $C=V(J)$ in \eqref{eq:minor}. A nonzero determinant term
of the square off-diagonal block gives a matching of all tested
sites by links. In each cut interior, the real sites in the test
are whole lines and every strictly lower dummy pair contributes
two sites. Its own tip adds one. The count is odd, so at least
one matched link crosses that cut. Summing the last inequality
of \eqref{eq:dual} over the matching gives
\[
      \sum_H q_H
         \le c(J)-c(B^\circ)+\sum_{r\in R}p_r
                    +\sum_H (p_{t_H}+p_{d_H}).
\]
The last sum cancels the left side. The penalty lines supply a
fixed $J$ even for an infeasible original instance. In a group
with no Archimedean assumption one may choose a single increase
of $T$ larger than the nonnegative right side of
\eqref{eq:comparison}, using the positive unit. This violates
the inequality if a root remains.
\end{proof}
\section{What a contraction remembers}\label{sec:rings}

The next invariant describes a contraction by a short list of
children and a few distinguished sites. We call the list with
its links a \emph{ring}. Its purpose is to specify all usable
passages through a blossom, including the passages needed when
it is later opened in the reverse direction.

\subsection{Units and legs}

At a node $K$, a child unit is either a plain line at $K$ or the
block of a child blossom $H$. A plain line offers its two sites.
The block of $H$ offers its bud and a set $P_H$ of interior
\emph{ports}. Its tip is private. The only possible links from
a block to other units are through the offered sites.
A \emph{leg} uses both sites of a plain line, or the bud and
one port of a block. Either direction is allowed. It specifies
a passage in the search and need not be a matrix link. We write
$\sim$ for a leg and $--$ for a tight link.

Each blossom $H$ has one of the following forms. All references
to children here mean direct child units at $H$.
\begin{description}[leftmargin=1.8em,style=nextline]
\item[Simple ring (S).]
Its children $1,\ldots,k$ have through legs $a_i\sim b_i$.
Writing $t=t_H$, we require the links in
\begin{equation}\label{eq:S}
        t\,--\,a_1\sim b_1\,--\,a_2\sim b_2\,--\,\cdots
                      \,--\,a_k\sim b_k\,--\,t .
\end{equation}
One of $a_1,b_k$ is designated as blocked. For $k=1$ the
only child must be a plain line.
\item[Forked ring (F).]
One additional child $0$ is a composite. Its bud $d_0$ is
blocked, and two distinct ports $A,B$ of child $0$ occur in
\begin{equation}\label{eq:F}
       t\,--\,d_0,\qquad
       A\,--\,a_1\sim b_1\,--\,\cdots\,--\,a_k\sim b_k\,--\,B,
                 \qquad k\ge1.
\end{equation}
The children $1,\ldots,k$ have the displayed through legs.
\end{description}
The blocked site must have no link to the exterior of $H$.
The ports $P_H$ are \emph{all} sites offered by the children
except that one. Together with \eqref{eq:gate} this proves the
external visibility rule by induction. A designation is part of
the data, even when additional sites happen to have no exterior
link. The two shapes are drawn in Figure~\ref{fig:rings}.

\RingsFigure

\subsection{Determining a passage from its exit}

A route starts at $t$, alternates a tight link and a leg, and
stops after a leg. It visits no child twice. For (S), start
at either end of the chain. Follow through legs until the last
visited child. There one may take any leg out of the site entered.
For example an entry at a bud allows any port as exit. For (F),
first enter $d_0$. Stop at a port of child $0$, or leave through
$A$ or $B$ and proceed along the chain as above. For each
child on the route interpret its chosen leg recursively down to
the plain lines. This selects a set of lines in that child.

\begin{lemma}[Port labels]\label{lem:tags}
Put $s=p_{t_H}$ and $W=-2s$. Every $x\in P_H$ has a specified
unique route of the above kind. Its selected set $S(x)$ is
nonempty. With $K$ the parent of $H$ and $S_x=\tau(S(x))$,
\begin{equation}\label{eq:ports}
       h_H(x)=s+S_x,\qquad
       h_K(d_H)+h_K(x)=S_x .
\end{equation}
Different ports have different selected sets and heights.
The only tight links between different children, or between
the tip and a child, are the displayed ones.
If $L_i$ is the signed sum on the through leg of child $i$, then
\begin{equation}\label{eq:W}
       W=\sum_{i=1}^k L_i
       +\begin{cases}0&\text{in (S)},\\
                 L_A+L_B&\text{in (F)},\end{cases}
\end{equation}
where $L_A,L_B$ are the signed sums on the two legs of child $0$.
In the auxiliary labels $W$ has an odd coefficient in every
child, and no coefficient of magnitude greater than two.
\end{lemma}

\begin{proof}
Induct on the tree. The sum of the two heights at the ends of
a child leg, viewed at $H$, is its signed sum, by induction or
the line equation. A tight link between units negates height.
Thus after the first leg the height is $s$ plus the first signed
sum, and subsequent legs add their sums. Each leg uses a nonempty
set of lines and the children have disjoint supports. This proves
the first equality of \eqref{eq:ports}, even for the blocked end
in (S). Since $p_{d_H}=q_H-s$ and $h_K(x)=h_H(x)-q_H$, the
second follows. Summing around (S) gives \eqref{eq:W}. In (F)
the two ports of child $0$ have heights $s+L_A,s+L_B$, giving
the stated extra term. Each chain child contributes a nonempty
set once. The two sets in child $0$ differ by induction, so their
symmetric difference supplies an odd coordinate there.

For clarity assign a tag $h_H(y)-s$ to \emph{every} site offered
by a child. On a chain child $i$, arrival at $a_i$ offers as
exits one end of a plain line, or one side of the partition
into bud and ports. Arrival at $b_i$ offers exactly the
complement. Thus each site has one description, either from the
left or from the right. Its tag is a nonempty prefix or suffix
sum, with a freely chosen last leg compatible with the entry.
In (F) include $L_A$ on the left and $L_B$ on the right.
The ports of child $0$ have their own one-leg tags. Its bud has
tag $W$.

Two left descriptions agree only with the same last child and
leg, by disjointness and induction. The same holds on the right.
Left and right descriptions can agree only if both cover the
entire chain. In (F) they then differ on child $0$. In (S)
with $k>1$ each last leg must equal its through leg because the
opposite description uses it as a through leg. Thus the only
duplication is $a_1,b_k$, both tagged $W$. For $k=1$ in (S)
this is immediate for a plain line. In (F) a chain tag cannot
equal $W$ because it includes only one of the two nonempty
contributions on child $0$, without cancellation. Nor can it
equal a single port tag of that child. Removing the blocked site
now gives uniqueness.

Finally a tight link to $t$ requires tag $W$. A tight link between
two children requires tags summing to $W$. For chain positions
$i<j$, two prefixes would exceed the required multiplicities in
child $i$, and two suffixes would do so in child $j$. A suffix
at $i$ and prefix at $j$ likewise overlap. A prefix at $i$ and
suffix at $j$ must leave no gap, so $j=i+1$ and both terminal
choices must be the through legs. In (F), pairing with child $0$
requires a full chain from one side and the complementary port
$B$ or $A$. These arguments compare multiplicities after factoring
out each fixed sign $\sigma_e$. All coefficients tested here have
magnitude at most four after subtraction, so they apply equally
to the scalar labels.
\end{proof}

In particular a leg of a composite has a nonzero signed sum.
Neither this assertion nor port uniqueness requires positivity
of its own length. The price of a newly formed gate can therefore
start at zero.
\section{The search forest and contractions}\label{sec:forest}

\subsection{Orientation and the order of events}

A phase starts with every remaining root sending, and all ordinary
top units idle. The search forest is separate from the tree of
cuts. Its vertices are the roots and the reached top units.
An edge records an actual tight link from a sending site $r$
of a parent to a site $g$ of a child. We call $g$ its entry.
A discovery reaches an idle unit by such a link and chooses the
following roles.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Unit and entry & Senders & Receivers\\
\midrule
Plain line entered at $g$ & mate of $g$ & $g$\\
Forward blossom entered at $d$ & all ports & $d$\\
Reverse blossom entered at a port $g$ & $d$ & all ports\\
\bottomrule
\end{tabular}
\end{center}
Thus every chosen exit makes a leg with the entry. Only offered
sites participate. A root is considered a separate unit.

\begin{procedure}{One search phase}
\item If a reverse length has just reached zero, perform the
release of Section~\ref{sec:release}, including its possible
immediate contraction.
\item Look for a tight link between senders of different units
(a \emph{collision}). If the roots are distinct, augment as in
Section~\ref{sec:renew} and end this phase. Otherwise apply
Section~\ref{sec:fold} and start the tests again.
\item If there is a tight link from a sender to an idle site,
make that discovery and repeat the tests.
\item Clear the indicated entries of forward units. Advance time
to the first positive event as in Section~\ref{sec:clock}, then
return to the first test.
\end{procedure}

Use fixed orders of site names for any choices left open.
At every positive time step a sender height falls by the step
size, a receiver height rises by it and idle heights stay fixed.
We verify the full price rule below.

\subsection{The arithmetic of a tree path}

Give each sender $i$ the key
\begin{equation}\label{eq:key}
            \gamma_i=h(i)+T
             =b_{\rho(i)}+\sum_{U\text{ on the path to }i}
                               \tau(S_U).
\end{equation}
Here $\rho(i)$ is its root. The sum takes one leg in each
nonroot unit on the path, including the last, with $S_U$
its selected lines. Indeed a tight parent link negates height
and the next leg adds its signed sum, by \eqref{eq:ports}.
The formula follows along the current forest without any
assumption about its history. In the auxiliary coordinates a
path uses each root or line at most once, with fixed sign.

\begin{lemma}[Sender keys]\label{lem:sender}
In any such forest the following hold.
\begin{enumerate}[label=(\roman*)]
\item Senders have different keys. A sum of two keys of senders
in different units determines the unordered pair among all such
pairs.
\item If a sum of two sender keys in the same nonroot unit $U$
equals a sum for senders in different units, the latter pair
consists of a sender in $U$ and its parent sender.
\item A tight link from a sender to a receiver of another unit
must be the recorded parent link.
\end{enumerate}
\end{lemma}
\begin{proof}
A path has a nonempty private signature in its last unit, namely
the selected set of the last leg, or the root coordinate. Only
paths ending there or below can use it. For a fixed entry this
signature distinguishes the exits by Lemma~\ref{lem:tags}.
In an equality of keys, or of sums as in (i), take a deepest
terminal unit on either side of the equality. On its coordinates
only paths ending in that unit can contribute. Such a path
must occur on each side and occurs at most once there. This
identifies one sender. Cancel its key and repeat if needed.

For (ii), on every coordinate outside $U$ the first sum is twice
the signature of the parent sender. Since the only possible
multiplicities are zero and one on each path, the two paths on
the other side must separately agree with this signature off $U$.
No strict descendant or different branch is possible. At least
one path ends at $U$, since there is no cancellation on $U$.
The other ends at the parent with exactly the prescribed exit.

For (iii), a link to the entry determines its sender by (i).
Only a reverse unit could have another receiver $z$. Write $r$
for its parent sender and $g$ for its chosen port. If $i$ sends
to $z$ tightly, then
$\gamma_i=\gamma_r+S_g-S_z$ by \eqref{eq:ports}.
On the coordinates of the unit, the path of $i$ uses either
nothing or exactly the leg for $g$, since the only exit there
is the bud. The first case requires $z=g$, and the second would
force $S_z=0$, impossible since $S(z)$ is nonempty.
All these comparisons involve at most four
signed signatures.
\end{proof}

In particular a collision requires $\gamma_i+\gamma_j=2T$.
There is at most one such pair in distinct units, even if many
matrix entries vanish. We will also use this observation after
an edit, when two equally priced senders may now lie in one unit.

\subsection{Folding two branches of one tree}\label{sec:fold}

We maintain one extra zero condition. For colliding senders $i,j$
and entries $g,e$ of any two distinct forest children attached to
$i,j$, respectively, require
\begin{equation}\label{eq:corner}
                             M_{ge}=0.
\end{equation}
It is initially vacuous. A discovery made in the absence of
collisions can create only a collision involving a sender with
no children. Section~\ref{sec:clock} will prove the condition for
a positive step. The exceptional contact at a release is handled
separately.

Trace the paths of a same-root collision back to their last
common unit.
\begin{itemize}
\item If the paths leave it by the same sender $r$, keep this
unit outside. The two remaining branches, joined by the
collision and with one read backwards, give a chain whose ends
both touch $r$. Either branch may be empty, but their union is
nonempty. Start with a nonempty branch and call its first entry
$g$. This is form (S) with $r$ temporarily in place of the tip.
\item If the two exits differ, their common unit has to be a
forward composite. Include it as child $0$ of (F). Take its
parent sender as $r$ and its bud as $g$. The two exits play the
roles $A,B$. The remaining branches joined by the collision
give the nonempty chain of (F).
\end{itemize}
The branches after the common unit have disjoint units. Thus
every through leg is an actual entry and exit of a unit, in
one order or the other. The case of (S) with a single composite
child will be treated by a projection below.

\paragraph{The border for a new blossom.}
Let $I$ contain all sites of the units being folded, including
their dummies, and $O$ all other old sites. Orient the rectangular
array with $r$ a row and $g$ a column, interchanging the two
sides if necessary. Call it $K$ temporarily. Set
\[
 u_i=\begin{cases}K_{ig}& i\in O,\\0&i\in I,\end{cases}
 \qquad v_j=\begin{cases}K_{rj}/K_{rg}& j\in I,\\0&j\in O.\end{cases}
\]
Add a tip row $t$ and a bud column $d$, replacing the array by
\begin{equation}\label{eq:border}
                \begin{pmatrix}K-uv&u\\ v&-1\end{pmatrix}.
\end{equation}
Here $u$ is a column and $v$ a row. Set $q_H=0$,
$p_t=h(r)$ and $p_d=-h(r)$. Mark $g$ blocked.
The new unit is forward, entered at $d$ from $r$.
Keep all forest children outside the fold attached to their
same sending sites, now using the new owner where necessary.

\begin{lemma}[Border and attachment]\label{lem:border}
This fold preserves the tests and all prices and links required
by the search invariants. It produces no collision, even after
further discoveries at the same time.
\end{lemma}
\begin{proof}
The Schur complement of $-1$ in \eqref{eq:border} is $K$.
The old interior and exterior submatrices have not changed.
The new row copies the required internal neighbors of $r$,
including $g$. The column of $g$ vanishes against the old
exterior, and the row of $r$ vanishes against the old interior.
The new gate obeys \eqref{eq:gate}, and $rd$ is tight and nonzero.
An older hidden site cannot acquire an exterior link across its
block. Such a link in the correction would require an old exterior
link at that site, to $r$ or to $g$. The same argument applies
to the copies. The new ring therefore has the required shields.
The heights of all old sites are unchanged. The slacks of the
copies are those of the copied links since $h(r)+h(g)=0$.
For a correction to an $O$ by $I$ entry the new slack is
\[
          h(i)+h(j)=(h(i)+h(g))+(h(r)+h(j)).
\]
Both terms are nonnegative whenever the correction is nonzero.

Every old sender in the fold still sends, because only a receiver
was blocked. A recorded parent link to a retained child could
change only if its sender $j$ is inside and its entry $i$ is
outside, with $ig$ and $rj$ present. The displayed equality
would make both tight. Now $r,j$ collide and $g,i$ are entries
of their distinct children, contrary to \eqref{eq:corner}.
Thus the links persist. Contracting a connected part of the
tree and retaining its one incoming link gives a forest.

The two colliding sites still send and have height sum zero.
Either they are in the same new unit or one is $r$ and the
other belongs to that unit. In the first case Lemma~\ref{lem:sender}(ii)
puts every possible distinct-unit collision between $r$ and
that unit. In the second case part (i) fixes the pair itself.
The row of $r$ was cleared there. Further discoveries cannot
alter this argument, since it applies to the enlarged forest
and the same two senders remain.
\end{proof}

\paragraph{A single composite child.}
When the chain in (S) has just one composite, its bud $d$ and
some port $y$ both meet $r$ tightly. In particular they have
the same side and $h(d)=h(y)$. Make the shear
\begin{equation}\label{eq:shear}
            y\ \gets\ y-\frac{M_{ry}}{M_{rd}}d
\end{equation}
and use the forward orientation entered at $d$. In the reverse
case transfer all children formerly attached to $d$ to $y$.
This operation avoids creating a chain of single-child composites.

\begin{lemma}[Direct projection]\label{lem:project}
The direct projection is valid whenever the child's length
is positive. It again excludes collisions at the same time,
even after discoveries.
\end{lemma}
\begin{proof}
The donor is a dummy. Against the exterior the two heights agree,
so all supported entries after the edit are feasible. Inside
the block only the entry with the tip can change by \eqref{eq:gate}.
Its slack at equality of the heights is $2q_H>0$ because
$h(y)+q_H+p_t=2q_H$. Older shields hold because the receiving
site $y$ is an offered port and the donor has no other interior
neighbor. In the forward case a child entry $e$ of $y$ has
$M_{de}=0$ by \eqref{eq:corner} applied to $r,y$.
In the reverse case a child entry $e$ of $d$ has $M_{ye}=0$
by the same argument for $r,d$. Thus the first kind of child
link survives and the second transfers with a nonzero factor.
Their heights give tightness in either case. After the edit
$r,y$ send with height sum zero, but $M_{ry}=0$.
Lemma~\ref{lem:sender}(i) proves the exclusion.
\end{proof}

\subsection{Clearing before the clock moves}\label{sec:clock}

When there is no collision or discovery, process forward units
in increasing forest depth. For each, use \eqref{eq:shear} for
every port $y$ on the required side with $M_{ry}\ne0$, using
its parent sender $r$ and bud $d$. In this case
$h(y)>h(d)$ by absence of a collision. Every correction against
the exterior is strictly slack, and the potential correction
against the tip has slack $h(y)-h(d)+2q_H>0$. Thus no tight
entry changes. The same shielding argument applies as in
Lemma~\ref{lem:project}. Once a cell $ry$ has been cleared it
cannot be recreated in this sweep. The only other way to edit
it is to edit $r$, which belongs to an earlier depth.
After the sweep a forward unit cannot collide directly with
its own parent at the next clock step without an intervening
structural operation.

Increase $T$ by $\delta$. Change the prices of roots and sending
plain sites by $-\delta$ and of receiving plain sites by $+\delta$.
In a forward composite increase both $p_d$ and $q_H$ by $\delta$.
In a reverse composite decrease both by $\delta$. All other
prices and lengths stay fixed. This is the advertised height
change on every offered site. Within a top unit all slacks stay
fixed. For the bud the only interior link is its gate. Across
distinct units only sender--sender and sender--idle slacks can
decrease. Hence we take the minimum over links between different units
and over reverse units, using the applicable expression in
\begin{equation}\label{eq:step}
  \frac{h(i)+h(j)}{2}\quad(i,j\text{ sending}),\qquad
  h(i)+h(j)\quad(i\text{ sending},\ j\text{ idle}),\qquad
  q_H\quad(H\text{ reverse}).
\end{equation}
With no pending release these are positive. If the list were
empty, every positive increase would be possible, contradicting
Lemma~\ref{lem:compare}. All parent links remain tight. For
colliding senders after the step, their two child entries
have height sum zero and have both risen. Their previous sum
was negative and therefore they could have no link. This proves
\eqref{eq:corner} before any release.

\section{A release, including a simultaneous contact}\label{sec:release}

This section treats a possible tie in \eqref{eq:step}. Deleting
a zero-length blossom changes the matrix, so the order in which
we process the events matters.

\subsection{Opening a reverse unit}

Let $H$ be reverse with parent sender $r$, entry port $g$, and
sending bud $d$. At expiry $q_H=0$. Write $t=t_H$, $s=p_t$.
By the formulas for a leg and a sending bud,
\begin{equation}\label{eq:expiry}
       2T=2\gamma_d-W=2\gamma_r+2S_g-W .
\end{equation}
Here $p_d=-s$ and $\gamma_d=\gamma_r+S_g$. Only one reverse
unit can expire at a time. For two of them the odd coefficients
of $W$ on one unit's lines would face only even coefficients
there in the other expression. Disjointness and
Lemma~\ref{lem:tags} give the contradiction.

Eliminate $t,d$ by the Schur complement, writing $\widehat M$
for the result. Apart from the deletions, only entries between
the old inside and outside can change by \eqref{eq:gate}.
With $i$ inside and $j$ outside, the correction is a fixed
nonzero scalar times $M_{it} M_{dj}$. Its slack is the sum of
the two slacks since $q_H=0$. All remaining gates, rings and
shields are respected, because every site with a new link to
the other side already touched $t$ or $d$. The top heights of
the surviving sites are unchanged.

Take the route from $t$ to $g$ and let $a$ be the site immediately
after $t$. Denote by $e$ an entry of any forest child formerly
attached to $d$. We have $h(a)=-s$ and $h(e)=s$. Both rose in
the preceding positive step, one in the reverse interior and
one as a receiver. Thus $M_{ae}=0$ before elimination and
$\widehat M_{ae}\ne0$ afterwards. This applies to every tight
interior neighbor of $t$.

\begin{enumerate}[label=(\roman*)]
\item If $\widehat M_{rg}\ne0$, enter at $g$ and take the
route backwards to $a$, activating its children in that order.
Attach the former children of $d$ to $a$. Make the other newly
exposed units idle.
\item Suppose $\widehat M_{rg}=0$. The old nonzero $rg$
has been canceled. Both $tg$ and $rd$ must have been tight by
the slack equation. By Lemma~\ref{lem:tags}, $H$ was simple,
$g$ the visible terminal and $a$ the blocked one. In particular
$S_g=W$. Since $M_{ra}=0$, now $\widehat M_{ra}\ne0$.
Enter at $a$, traverse the whole chain to $g$ and attach
the former children of $d$ to $g$. Here $\widehat M_{ge}\ne0$
by the same two-rising-sites argument.
\end{enumerate}
These are genuine forest paths of tight links. Orientation of a
child is determined by its new entry. All other old forest links
outside the opened unit persist. In the second case we may
interchange the names of the two terminals in the description of
the new path. Thus write $g_*$ for its first site and $a_*$
for its last sender. In both cases $h(g_*)=h(g)$.

\paragraph{Cancellation in characteristic two.}
Over $\mathbb F_2$, consider rows $r,t$ and columns $g,a,d$
immediately before release. Eliminating $td$ can give
\[
 \begin{array}{c|ccc}
       & g&a&d\\ \hline
 r &1&0&1\\
 t &1&1&1
 \end{array}
 \qquad\longrightarrow\qquad
 \begin{array}{c|cc}
      &g&a\\ \hline
 r&0&1
 \end{array}
\]
because the first two entries in row $t$ are added to those
in row $r$. The old entry at $g$ disappears by $1+1=0$.
The other entry becomes $0+1=1$, so case (ii) can enter at $a$.

\subsection{Which collision could survive?}

\begin{lemma}[At expiry]\label{lem:expire}
After the opening, the only possible collision is between $r$
and $a_*$, and it requires a simple ring traversed in full.
If the original entry link was canceled, there is no collision.
\end{lemma}

\begin{proof}
Suppose two senders in different units have height sum zero.
Add their new signatures \eqref{eq:key} and compare with
\eqref{eq:expiry}. Off the lines of $H$ each must agree with
$\gamma_r$, since their sum is twice that signature there.
Consequently each is either $r$ itself or a sender of the
activated chain. Indeed a path not passing through the opened
part would have to duplicate the old sender $r$, and a path
going on to an old child of $d$ would use additional private
coordinates. On $H$ the required sum is $2S_g-W$.
Every direct child of $H$ has an odd coefficient in this
expression. Thus together the two paths must visit every child.
The paths in the chain use prefixes, so one of them reaches
the last child.

They cannot both visit the first child. For a one-child
chain this follows from their distinct units. Otherwise one
path continues out of the first child using precisely the
reversed route leg. If entry there is at a port or on a
plain line, both paths must use the same leg, giving only
even coefficients there. If entry is at a bud, the old route
left by that bud and therefore used the prescribed through
leg of this child. In this case the restriction of $S_g$ to
that child equals the restriction of $W$. The continuing path
already supplies all of $2S_g-W$ there, leaving nothing for the
other path. In the canceled case the same computation uses
$S_g=W$ and the full through leg in either direction.

It follows that the other sender is $r$. The last sender must
have height $-h(r)=h(g_*)$. These two different sites are
among the sites offered by the former children of $H$.
The only repeated height among them is that of the two
terminals in (S). The route must therefore use the entire chain,
and the other terminal is $a_*$. In case (ii) the possible
link is exactly the canceled $rg$. The comparison used at most
two path signatures, two copies of $\gamma_r$, two of $S_g$
and one $W$. In particular the scalar test in
Section~\ref{sec:labels} still applies.
\end{proof}

If the remaining possibility in case (i) occurs, immediately
fold this entire simple chain at $r$ with first entry $g$.
This is either a multi-child fold or a one-plain-child fold.
There is a detail here. The old children of $d$ now have $a$ as their parent sender. The usual zero \eqref{eq:corner}
for $g,e$ need not hold in $\widehat M$. Nevertheless their
links survive the fold. Orient $r,e$ on one side and $g,a$
on the other. In these coordinates
\begin{equation}\label{eq:detcorner}
  \widehat M_{rg}\widehat M_{ea}
    -\widehat M_{ra}\widehat M_{eg}
             = M_{rg}\widehat M_{ea}\ne0 .
\end{equation}
Indeed $M_{ra}=0$ by the old block, and $M_{eg}=M_{ea}=0$
by the positive step. The change to these four entries has
rank at most one, so its determinant vanishes. Dividing
\eqref{eq:detcorner} by $\widehat M_{rg}$ gives exactly the
new $ea$ entry in \eqref{eq:border}. These are all attachments
at risk, since $r,a$ are the only possible colliding pair.
The rest of Lemma~\ref{lem:border} applies, including the
exclusion of subsequent collisions at the same time.
If the immediate fold is unnecessary, there is no collision
and condition~\eqref{eq:corner} holds vacuously.

\subsection{Why there are only linearly many events}

\begin{lemma}\label{lem:count}
A phase has $O(n)$ discoveries, structural changes and positive
time steps in total and ends with a distinct-root collision.
Every cut at that collision has positive length.
\end{lemma}
\begin{proof}
Use induction starting with positive lengths at the beginning
of a phase, vacuously at initialization. A newborn zero-length
unit is forward. Lemma~\ref{lem:border} excludes all collisions
until a positive step, even after discoveries. At that step its
length becomes positive. Only a reverse length can fall to zero,
and it is released before any collision is used. Thus every
direct projection has the positive length it requires and
every cut at augmentation has positive length.

Call a unit old if present somewhere in the inclusion tree at
phase start. With $l$ ordinary lines, a forest of such rings
has at most $l-1$ branching nodes, and at most $l$ unary nodes
because only a plain child admits one. An old unit can be
exposed and reached at most once. Indeed once reached it can
be released, can change from reverse to forward, or can be
included in a new ring. A new ring stays forward as long as
it is on top, and if buried it is buried in another new ring.
Thus nothing buried anew is exposed again in the phase.
The same argument bounds the total births by the size of the
resulting forest in any prefix. It also bounds the total
number of child incidences in all openings and folds by $O(n)$.

It remains to count projections of a child already forward.
After one, no further collision is possible until a positive
step. At that step the preliminary sweep clears all such direct
entries. Consequently two such projections require an intervening
discovery, opening, change of orientation or birth. These were
all counted above. There are linearly many steps because each
step brings a release, a collision or a discovery and a release
takes priority over ties. All nonterminal operations have now
been bounded for every finite prefix. Whenever no such operation
is available, the price argument guarantees a next event.
Hence the search reaches a distinct-root collision.
\end{proof}
\section{Augmentation and the next phase}\label{sec:renew}

When the two trees are different, follow the two branches from their
roots to the collision. They use disjoint top units. In each traversed
unit take the leg from the entry site to the chosen sender. Inside a
composite use the route of Lemma~\ref{lem:tags}, read in the required
direction, and recurse. The resulting list specifies which lines to
toggle. Every visited composite $H$ has one port $x_H$ paired by a
link with the exterior, one bud used at its parent level, and an
internal route from $t_H$ to $x_H$. We call it \emph{visited} even
when that route skips some children.

A matching in the support of a matrix can have a zero determinant.
There is a second issue here. We have to leave a usable representation
for every surviving cut. We give a local elimination proof of both
facts. It uses two fresh indices at each visited node, and processes
the nodes from the bottom up. All cuts have strictly positive length
during this operation by Lemma~\ref{lem:count}.

\subsection{Tight entries under a pivot}

Use the principal pivot of Section~\ref{sec:matrix}, always on two
opposite sites $u,v$ at the \emph{same} tree node $K$, with
$M_{uv}\ne0$ and $p_u+p_v=0$. Negate their prices and switch their
sides. On other sites the Schur correction is a sum of products on
the paths $i,u,v,j$ and $i,v,u,j$, divided by a nonzero pivot.
Entries incident to a pivot site are obtained from the opposite one by
scaling, with the pivot itself inverted up to sign.

\begin{lemma}[Local calculation]\label{lem:local}
The price inequalities persist. For entries $ij$ whose tree path
passes through $K$, keep $M_{ij}$ if $h_K(i)+h_K(j)=0$ and put zero
otherwise. In this table of tight entries, the calculation at $K$
is just a principal pivot. Entries whose path avoids $K$ have
unchanged tight part.
\end{lemma}

\begin{proof}
Each product just described pays at least
$\dist(i,K)+\dist(K,j)$, since the two pivot prices cancel.
This dominates $\dist(i,j)$, strictly if the path avoids $K$.
Equality requires both factors tight. For an incident entry the
negated price is the price of the opposite pivot, at the same
location. This proves all three assertions, including preservation
of zeros at equality when the tight calculation gives zero.
In using the table we need only entries between different components
after removing $K$, and entries incident to sites at $K$. No product
uses an ignored entry.
\end{proof}

Throughout the tight calculation a nonzero scaling of an index means
scaling its row and column by the same factor. Under a pivot the
factor is inverted on pivoted indices, as follows by substituting in
\eqref{eq:ppt}. In particular the support statements below are
independent of such scalings.

\subsection{The two indices passed to the parent}\label{sec:pass}

Here is the precise interface between levels. Just before a visited
child $C$ is processed at its parent, there are two indices at the
parent in the positions of the old leg $d_C,x_C$. They are the
old bud $d_C$ and a fresh index $D_C$. In the tight table against
the exterior of $C$ (excluding these indices), they have the old
contacts of $d_C,x_C$, respectively, at the old heights measured
at the parent. They have no mutual tight entry. At this stage $D_C$
has yet to be pivoted. Inside $C$ there are the following sites.
\begin{enumerate}[label=(\roman*)]
\item A new tip $T_C$ has across the cut a nonzero scalar multiple
of the tight row of $D_C$ against the exterior, with zero tight entries
to $d_C,D_C$ themselves. Its height at the parent equals $p_{D_C}$.
\item A port $z_C$ has the single tight exterior entry to $d_C$,
which is nonzero. Its height at the parent is $-p_{d_C}$.
\item For every old port $w\ne x_C$ there is a port with the old
exterior height and tight row of $w$ up to nonzero scaling, and
no tight entry to $d_C,D_C$. Together with $z_C$ these are all
new ports. All other interior sites have zero tight part across
the cut.
\end{enumerate}
Old contacts are read with the substitutions
already made on other branches. A copy rule applies to
the \emph{whole} opposite row, including other copies. Thus copying
on both sides multiplies an old entry by both factors.

\begin{lemma}[Using a child]\label{lem:proxy}
In a tight calculation at $K$, replace the leg of each visited
child by $d_C,D_C$. Pivot both of these indices, each on its
designated link at $K$. Then delete the old $d_C$. For purposes of
links at $K$ the result is exactly the reduced calculation with
the pivoted $d_C$ renamed $z_C$, up to scaling. The pivoted $D_C$
is the new bud, and $T_C$ has just the tight exterior contact with
this bud. The bud has no other tight interior contact.
\end{lemma}

\begin{proof}
Write $P$ for the pivot sites at $K$, and write $Q=M[P]$,
$U=M[P,\bar P]$ in the tight calculation. The pivot sites
are at $K$, so every entry incident to one is in the table.
Invertibility of $Q$ in each application will be proved below.
For a surviving interior site $i$ of $C$ put $v_i=M[i,P]Q^{-1}$.
Equation~\eqref{eq:ppt} reads
\[
       M'[i,P]=v_i,\qquad M'_{ij}=M_{ij}-v_i U_{:,j}
                       \quad (j\notin P,\ j\text{ exterior to }C).
\]
The old row of $z_C$ on $P$ is $\alpha e_{d_C}^{\mathsf T}$
with $\alpha\ne0$, and $M_{z_C j}=0$ for these $j$. Thus both
formulas give $\alpha$ times the new $d_C$ row. In particular
a link between two substitutes has the corresponding entry
of $Q^{-1}$ multiplied by both factors. This proves the
renaming rule even when both ends were old buds.

On $P$ the row of $T_C$ is $\lambda e_{D_C}^{\mathsf T}Q$
with $\lambda\ne0$. On the remaining exterior sites it is
$\lambda$ times the corresponding row of $U$. Thus
$v_{T_C}=\lambda e_{D_C}^{\mathsf T}$, and the second formula
gives zero at every remaining exterior site.
A different retained port of $C$ cannot meet the new bud tightly,
since its old height at $K$ differs from that of $x_C$. Nor can
$z_C$, since $p_{d_C}+h_K(x_C)$ is a nonempty signed sum.
Other interior sites have zero tight part on $Q$. This proves the
assertions. Only entries across the cut were used, so the ignored
part of the table in Lemma~\ref{lem:local} never enters this argument.
\end{proof}

\subsection{One node, including a change of fork}\label{sec:rotation}

We prove that this interface can always be built. At a visited $H$
use the reduced table with the replacements in Lemma~\ref{lem:proxy}.
In particular the exit $x=x_H$ is represented at $H$, even if it
originated several levels deeper. Put $s=p_{t_H}$ and
$\xi=h_H(x_H)$ before the replacements, so the representative has
price $\xi$. Introduce $T_H$ at $H$ and $D_H$ at its parent with
initial prices
\begin{equation}\label{eq:newprices}
             p_{T_H}=-\xi,\qquad p_{D_H}=\xi-q_H.
\end{equation}
Give $D_H$ the side of $x$ and copy the row of $x$ against the
exterior of $H$, putting zero elsewhere. Give $T_H$ the opposite
side and a single link to $x$, of value $1$ in its row. If
$x=D_C$ is a child copy, put the same proportion of that link at
$T_C$ as required by (i), extending its row as a copy. This factor
is known from the pivot that made $T_C$ below. Set all remaining
new entries to zero and impose skew symmetry. The copied row travels
exactly $q_H$ towards the exterior and loses that much price, so
these operations respect the metric inequalities. The extra link
in (i) is tight because $h_H(T_C)=p_{D_C}$.

Write the internal route as
\[
 t_H\,--\,u_1\ \sim\ v_1\,--\,u_2\ \sim\ v_2
 \ \cdots\ --\,u_\ell\ \sim\ v_\ell=x,
\]
where $\sim$ is a leg. In the reduced table pivot in order on
\begin{equation}\label{eq:localpiv}
 (t_H,u_1),\quad (v_i,u_{i+1})\ (1\le i<\ell),\quad (x,T_H).
\end{equation}
Use these same pivots in the full matrix. Delete $t_H$ and the old
buds of the visited children. The old $d_H$ is still needed one
level up. Primes on the remaining sites of pivoted legs denote
their images under Lemma~\ref{lem:proxy}. Thus a used plain line
stays a plain line, and a used composite leg has its two kinds of
end interchanged. The chosen port is now represented by the new bud $D_C$,
and the old bud by the port $z_C$. The other ports remain available.

\begin{lemma}[Renewal of a ring]\label{lem:rotation}
All pivots in \eqref{eq:localpiv} are legal. They give a ring on
the same children, with tip $T_H$ and blocked site $x'$, and
establish (i)--(iii) for $H$ with $z_H=u_1'$.
\end{lemma}

\begin{proof}
The only possible extra tight edge on the pivot sites is
$t_H x$ when a simple ring is traversed in full. Indeed the ring
links are those of Lemma~\ref{lem:tags}, and a single leg has no
tight link between its two sites at this level. In the full
traversal $u_1$ is the blocked terminal. The first pivot is safe
even in this case and the other indicated pivots remain nonzero.
This proves legality by Lemma~\ref{lem:local}.

Here are the elementary rules for reading the result. A pivot
on a tight link leaves the inverse link. Each pivoted end receives
the old links of its partner up to scaling. When a pivot with ends
$u,v$ has the two additional links $i u$ and $v j$, it joins
$i$ to $j$ through the Schur term if there was no $ij$ term.
For the internal links in the reduced table these rules give
the following complete description.
\begin{enumerate}[label=(\alph*)]
\item The reversed used path starts at $T_H$, goes to $x'$,
and follows the used legs and the inverse links backwards to $u_1'$.
\item In a simple ring let $f$ be the other old neighbor of $t_H$.
It is joined to $u_1'$ by the first pivot. If $f=x$, the last
pivot turns this into the link $u_1'T_H$. In a fork there was
no second neighbor of the tip.
\item Any unused continuation link at $x$ now ends at $T_H$.
All unused links away from the two ends remain. Each transfer
has just one nonzero term. In particular the first pivot cannot
cancel a link between two other children, since its leg entry
$u_1$ has no other internal link at this level.
\end{enumerate}

To see the shape explicitly, first take a simple ring and orient
the chain so the route starts with $a_1$. If it leaves the last
visited child $j$ by $b_j$, the new order after the tip is
\[
                    j,j-1,\ldots,1,k,k-1,\ldots,j+1 .
\]
The suffix is empty for $j=k$. In Figure~\ref{fig:renew}
the pivots are $(t_H,a_1),(b_1,a_2),(b_2,T_H)$. The first
moves the link $t_H b_3$ to $a_1'b_3$ and the last moves
$b_2a_3$ to $T_Ha_3$. The middle pivot retains its link
inverted. Reading from the new tip gives the order $2,1,3$.

\RenewFigure

If the route leaves by a different port,
the entry at $j$ was its bud. Now $x'$ is the bud at $j$, and
the sites corresponding to $a_j$ and $b_j$ are two different
ports there. Child $j$ is the new fork, with the other children
in the displayed cyclic order. The chain is nonempty since a
one-child ring can only have a plain child.

In an old fork call the two ports $A,B$. If the route stays
in the fork child, it leaves by $x$. For $x\notin\{A,B\}$
the fork persists with ports $A,B$. For $x=A$ the new tip
links the new bud and the start of the chain, and the new bud
forms a leg with the retained $B$. This gives a simple ring.
The case $x=B$ is the reversal. If the route continues from $A$
into the chain, the new bud corresponding to $A$ and the retained
port $B$ form a through leg. Insert this leg between the reversed
prefix and the remaining suffix, using (c) if the suffix is empty.
The same two possibilities at the last child give a simple ring
or a fork there. This exhausts the shapes.

It remains to check the rows going outside $H$. The only old
exterior contact of $t_H$ was $d_H$, so $u_1'$ receives exactly
that contact. Its height at $H$ is $s$, as required. Every middle
pivot interchanges the two exterior rows up to scaling, retaining
their respective heights on the opposite sites. The last pivot
gives $x'$ no tight exterior contact and transfers the old row of
$x$ to $T_H$, with height $\xi$ at $H$. In fact,
$M_{T_H x}=1$ before this pivot, so \eqref{eq:ppt} makes the
new $T_H$ row against the exterior exactly the incoming $x$
row. This is the factor one used to extend a copy one level up.
To check that the initial row was preserved, observe that if the
first pivot has a second terminal $f$, its exterior row also receives
a nonzero multiple of that of $u_1$. Exactly one of the two old
terminals was blocked. Thus one copy of the visible terminal row
survives, with the same height. If $f=x$, the blocked one was
$u_1$ and the transfer to $T_H$ is unchanged.
The row of the new $D_H$ was zero on the pivot sites. Moreover,
a path between two exterior sites through $H$ backtracks over
the positive edge of $H$, so no exterior tight entry changes there.
These facts give (i)--(iii), including the claimed correspondence
for every port other than $x$. The child substitutions are justified
by Lemma~\ref{lem:proxy}. The interior of any unvisited child keeps
its tight links, and an interior site with no tight exterior entry
cannot acquire one by a pivot outside the child. This completes the
induction from plain children.
\end{proof}

\subsection{The top calculation}

At the top use the child substitutions once more. Suppose $l$ top
units other than roots occur on the two branches. The selected
indices consist of $l$ entry sites and $l+2$ senders including
the two roots. A tight perfect matching of these sites must contain
a sender--sender link. There is at most one such link by
Lemma~\ref{lem:sender}, since only one sender per used unit occurs.
It is the collision. The remaining links must connect senders to
entries. Each is forced by the parent assertion in the same lemma,
and two sites of a single used leg cannot have height sum zero.
Thus the displayed matching is unique in the tight table.

For a bipartite matrix with a unique supported perfect matching,
there is a row with just one neighbor. Otherwise, following a
nonmatching edge and then the matched edge back from each row
produces an alternating cycle and hence a second matching.
Pivot on the forced edge. The still unprocessed tight submatrix
is unchanged, because the row has no second entry there.
Iteration and Lemma~\ref{lem:local} solve the entire top calculation.
Discard the two roots and the old buds of visited top units.
Equation~\eqref{eq:newprices} after both sign changes gives
$p_{T_H}+p_{D_H}=q_H$. Every traversed real line has changed both
sides and price signs. The links and shielding conditions at this
point are proved for the tight part of the matrix.

\subsection{Removing strict entries}\label{sec:clean}

The strict entries left over by a pivot matter for the next phase.
We give the cleanup, now writing $t,d$ for the current tip and bud
at each $H$ and $b$ for its designated blocked site. Each removal
of $M_{iy}$ by a donor $j$ means adding
$-M_{iy}/M_{ij}$ times index $j$ to index $y$, on both axes.
Only sites on the same side are combined.

\begin{enumerate}[label=\arabic*.]
\item In child-first order clear $t$ against the exterior except
$d$, using $d$. For a nonzero entry removed at $y$,
$p_y>p_d+\dist(d,y)$ by strictness and the gate identity.
\item In parent-first order clear $d$ against the interior except
$t$, using $t$. Now $p_y>p_t+\dist(t,y)$.
\item In child-first order clear $b$ against the exterior except
$d$, using $t$. Since $p_b+p_t=\dist(b,t)$,
again $p_y>p_t+\dist(t,y)$. The entry $bd$ is already zero.
\end{enumerate}
In each pass the triangle inequality gives strict slack on every
correction term. All tight entries, including each denominator,
remain unchanged. Each donor is a dummy.

Here are details of the ordering. In the first pass a previously
cleared tip has zero entry to both indices of the gate now in use,
since that gate is outside its cut and distinct from its own bud.
In the second pass the first shield makes the changes local to
$H$ and its bud. An inner tip is never edited, since it already
misses $d$. An ancestor or disjoint gate keeps its shields.
For the last pass the donor sees only the interior and $d$.
An already blocked descendant misses this donor, and a disjoint
blocked site cannot be edited because it misses $b$. A disjoint
tip likewise misses $b$ and a disjoint bud can acquire no entry
in its own interior. An ancestor bud misses $b$, and an ancestor
tip, if edited, receives only entries inside that ancestor. The
inner gates keep their shields since their tips miss the donor
and none of their interior sites is edited. This also explains
why the last pass works when $b$ itself is a child bud.

\begin{proposition}[Exchange]\label{prop:exchange}
The resulting matrix satisfies the representation invariant with
the indicated lines toggled and the two roots removed. The
new ordinary basis has two fewer roots. The resulting rings and
prices start another phase, or certify optimality.
\end{proposition}

\begin{proof}
Fix any test set $C$ of the real sites still present after deletion.
Track the test minor in \eqref{eq:minor} from the beginning of
the exchange. A fresh index is initially outside this minor.
Every pivot toggles membership of its two indices by
\eqref{eq:pptminor}. All fresh gate indices are pivoted once and
end up in the minor. Every discarded old gate index and each of
the two roots belonged to the minor and has been pivoted out.
The real toggles are exactly the selected whole lines. Thus the
new test is precisely the one required, and the cleanup preserves
it. Testing the new $B$ itself leaves the dummy minor, which is
nonsingular by the innermost-tip argument of Section~\ref{sec:state}.
Hence $B$ really is a basis. All the remaining conditions follow
from the preceding calculations and Lemma~\ref{lem:tags}, applied
with the new signs.
\end{proof}

Starting with the $m$ roots, repeat. Lemma~\ref{lem:count} and
Proposition~\ref{prop:exchange} give exactly $m/2$ augmentations
when $m$ is positive and even. Lemma~\ref{lem:compare} and the
penalty test prove correctness.

\section{How to spend only a quadratic number of probes}\label{sec:cost}

Let $N$ be a sufficiently large constant times $n$. It bounds the
number of used site names in a phase, allowing a fresh name for
every insertion and replacement. Renumber at a phase boundary.
We write $\softO$ for a bound suppressing powers of $\log(n+2)$.
We count field and price operations separately. An entry probe asks
for the current field value, including all pending corrections.

\subsection{Representing the two trees}

Keep the inclusion tree by parent links and ordered lists of direct
children, with a constant number of site names per child to specify
the ring. Store the blocked site. For every physical site one top
owner and a visibility bit suffice at search time. In a traversal
of the inclusion tree, the marks to suppress are the tips and
the blocked sites of all nodes, and a top unit's own bud is kept
separate. Equivalently, expose the sites of the children, delete
the blocked site, and add the bud. This can be done with one
flat list of sites, by setting bits for the suppressed names.
Subtree intervals give constant-time containment queries.
At an event one may rebuild this information, the forest of
reached units, its depths and the lists of senders and receivers
in $O(N)$ operations. A contraction reads at most two parent
chains. A release reads the one ring that is opened, locates
the incoming site in a child and follows the dictated segment.
The total number of direct children opened during a phase is $O(N)$.

Even for the final exchange it suffices to spend $O(N^2)$ such
operations. For each visited node, a pass over the sites will find
the representatives needed in Section~\ref{sec:pass}. Store a
pointer from an old port to its image, updating it by the row
transfers in Lemma~\ref{lem:rotation}. Ring lists can also be
rewritten explicitly. The top pivot order can be found from one
table of tight entries on the chosen indices. Maintain degrees and
a queue of rows of degree one, deleting each matched column from
all remaining rows. This costs $O(N^2)$ including the initial
table. No test for a nonsingular minor is used in finding a route.

\subsection{Finding the next contact}\label{sec:probes}

For zero slack, sort the senders by height. They are distinct by
Lemma~\ref{lem:sender}. For each sender or idle site look up the
negative of its height. At most one matrix probe results. Check the
unit and side restrictions and give collisions priority as in the
search. Even repeating this scan at each event costs only $O(N^2)$
probes and $O(N^2\log N)$ comparisons per phase.

For a positive step, first do the clearing sweep. Read the least
reverse length, if any, as a cap. For each sender $i$ create
two sorted streams, one with the other senders $j$ in different
units and one with idle sites $j$. Use only opposite sides. The
keys are
\begin{equation}\label{eq:streams}
            (h(i)+h(j))/2 \qquad\text{and}\qquad h(i)+h(j),
\end{equation}
respectively. Start each stream strictly above zero by binary
search. Use a heap to merge the streams, stopping at the cap
\emph{before} probing any equal key. For a zero matrix entry advance
just that stream. For the first nonzero entry stop at its key.
We are free to rescan at zero slack after moving.

These streams do not require quadratic initialization. Sort once
per step for each target class and side. On the sender lists
keep the end of the run of equal owner at each position, computed
by one backwards pass. A forbidden run can thus be skipped in
constant time, even if a single unit supplies most senders.
Heap operations cost $O(\log N)$ comparisons each.

\begin{lemma}[Failed probes]\label{lem:probes}
The sum of the numbers of popped stream entries is $O(N^2)$ in
a phase, even though the matrix is edited between steps.
\end{lemma}

\begin{proof}
Fix a source $i$ during a continuous period in which it sends.
For every still existing $j$, $h(i)$ decreases at rate one and
$h(j)$ increases at rate at most one, including at hidden sites.
Structural changes without time advance leave these heights
unchanged on surviving names. Thus $h(i)+h(j)$ never increases
during this period. Every popped entry has nonpositive sum by
the end of that step, including a zero entry tied with the winner.
It cannot be popped again with this source in the same period.

The total number of sending periods is linear. A contraction
retains the old senders. A release removes just the sending bud.
Changing a reverse unit to forward can stop only its bud from
sending. These are all possible losses before augmentation,
and there are $O(N)$ of them by Lemma~\ref{lem:count}. Add the
final sender count. Charging at most $N$ targets to each period
proves the claim.
\end{proof}

With $O(N)$ heap initializations, this costs
$O(N^2\log N)$ comparisons and $O(N^2)$ field probes. The
strict clearing sweeps and the control passes cost a further
$O(N^2)$ probes and elementary operations. We next account for
applying the changes these passes specify.

\subsection{Moving the cost of a dense change into a batch}\label{sec:buffer}

Let $b=\lceil\sqrt N\rceil$, and let $R(N)$ suffice for an
$N\times b$ by $b\times N$ product, including packing and
unpacking. Store the full alternating matrix, filling unused
positions with zeros. Keep a representation
\begin{equation}\label{eq:buffer}
       M=L M_0 L^{\mathsf T} + U V^{\mathsf T},
       \qquad U,V\in F^{N\times f},\quad f<b.
\end{equation}
The sparse factor $L$ has a diagonal one and at most one extra
entry in each row. With at most four base entries and one dot
product a probe costs $O(b)$. Append rank-one terms until the
width reaches $b$, then materialize the two summands, and reset
$L=I$, $f=0$. A materialization costs $O(N^2+R(N))$.

A border uses one outer product on the old rectangle and one
new row and column, with their skew counterparts. Deleting a gate
by a Schur complement, copying an index, a two-site pivot, and
clearing an entire list by a single donor each cost $O(1)$ rank-one
terms. Indeed for a simultaneous shear $I+a e_d^{\mathsf T}$ the
quadratic term vanishes since $M_{dd}=0$, leaving two outer
products. A pivot has a rank-two correction on the complement
and changes two rows and columns. In each case the factors are
obtained by $O(N)$ probes and scalar operations, taking the
needed snapshots before any append. A retired index can be
ignored until renumbering. All these changes, including the
three passes in Section~\ref{sec:clean}, cost $O(N)$ terms per
phase, with one qualification concerning the repeated sweeps.

\paragraph{Repeated projections.}
The pre-step sweep can use $\Theta(N)$ different donors in a
single step. Charging a new outer product to each would be too
expensive. For a forward unit reserve its bud $d$ as donor for
its ports. For the shear $y\gets y+\alpha d$, add $\alpha$ in
position $(y,d)$ of $L$ and add $\alpha$ times row $d$ to row
$y$ in \emph{both} $U$ and $V$. This takes $O(b)$, and gives
exactly the congruence in \eqref{eq:buffer}. Indeed a donor row
of $L$ is an identity row and its targets have no other donor.
The reservations of distinct active units are disjoint.

Before a unit with such a reservation is absorbed, retire it.
If its column of extra coefficients is $a$, write
$L=L'+a e_d^{\mathsf T}$. Keep $L'$ and append the two terms
\[
     a(e_d^{\mathsf T}M_0 L'^{\mathsf T})
          +(L'M_0 e_d)a^{\mathsf T}.
\]
Again the quadratic term is zero. Both vectors are available by
a sparse pass. Now the sites can participate in another reservation.
A materialization simply clears all extra coefficients. Each
reservation begins at a forward activation or creation and ends
at most once. Retire the remaining reservations before the final
exchange, or materialize once. This proves the $O(N)$ bound on
the number of appended terms, while $O(N^2)$ elementary shears
in the sweeps take $O(N^2b)$ work including their probes.

\begin{proposition}[Cost of the field operations]\label{prop:cost}
The field and storage cost per phase is
\begin{equation}\label{eq:tariff}
             O\bigl(N^2 b+(1+N/b)(N^2+R(N))\bigr).
\end{equation}
In addition there are $O(N^2\log N)$ comparisons, elementary
price operations and index operations, apart from possible
logarithmic overhead for index arithmetic.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:probes} and the preceding count of scans,
probes, shears and factors. Every full materialization consumes
$b$ appends. The initial setup and final compaction allow a
constant number of extra dense passes or partial batches.
\end{proof}

\subsection{A finite rectangular multiplication program}\label{sec:rect}

The external algebraic result used here is
$\omega_F(1,\tfrac12,1)=2$ over every field, in the sense of
tensor rank~\cite[Theorem 1.2 and Corollary 4.17]{AVZ}.
See also Uzna\'nski~\cite{Uz}. We spell out why this supplies
the uniformity in Theorem~\ref{thm:arith}.

\begin{lemma}\label{lem:kernel}
For every $\eta>0$ there is one finite program over the input field,
using only field operations, equality and ordinary control and
addressing, with $R(N)=O_\eta(N^{2+\eta})$.
\end{lemma}

\begin{proof}
Over $\mathbb Q$ choose an integer $a\ge2$ and a fixed rank
decomposition for dimensions $(a^2,a,a^2)$ of rank
$r<(a^2)^{2+\eta/2}$. Such a choice follows by using a strictly
smaller exponent allowance in the tensor-rank estimate and then
taking $a$ large. A decomposition is a list of $r$ pairs of
linear forms in the two inputs and a linear recombination of the
$r$ products for each output. All coefficients lie in
$\mathbb Z[1/D]$ for one positive integer $D$. Comparing the
bilinear coefficients proves the identities in this ring, so they
hold in any field where $D\cdot1\ne0$.

For each prime divisor $p$ of $D$ choose once and for all such a
decomposition over $\mathbb F_p$, allowing its own $a,r$.
It works over every extension of $\mathbb F_p$. Testing the finitely
many $p\cdot1$ for zero selects a valid list. All constants can
be made from zero and one, with inversion only after the test.
Thus the program and its cost constant can be chosen before the field.

Pad the outer size to the next power $s$ of $a^2$ and the inner
size to $\sqrt{s}$. The result fits since $s\ge N$ and $\sqrt{s}$
is an integer. Recursively use the list on blocks. Bilinearity with
the left input always multiplied on the left justifies the block
identity. The recurrence is
$R_0(s)\le r R_0(s/a^2)+O_{a,r}(s^2)$, counting linear
combinations and copies. Summing the geometric series gives the
claim, with room for logarithmic addressing costs. For each of the finitely many lists the padding factor
$s/N$ is bounded by its constant $a^2$. The list is chosen
independently of the input dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arith}]
Give each line and root a different power of $32$ times the price
unit as its auxiliary label, as justified in Section~\ref{sec:labels}.
The powers require $O(N)$ additions by repeated doubling.
Each price operation on the two components now takes constant
arithmetic work. Use Lemma~\ref{lem:kernel} with $\eta=\eps/2$.
Substitution into \eqref{eq:tariff} gives
$O_\eps(N^{5/2+\eps/2})$ per phase before logarithmic overhead.
Indices for arrays, heaps, paths and recursion frames have
$O_\eps(\log(N+2))$ bits. Even if implemented by elementary
operations on their binary digits, addressing and loop control
cost at most a fixed polynomial in that logarithm per operation.
Absorb it into $O_\eps(N^{\eps/2})$. Initialization and output
fit within one phase allowance. The $m/2$ exchanges and the
odd-rank test prove the stated bound.
\end{proof}
\section{Exact comparisons on logarithmic words}\label{sec:word}

In this section all primary costs are integers, and the auxiliary
labels are the actual coordinate vectors of
Section~\ref{sec:labels}. No exponentially large power is stored.
There are $O(N)$ auxiliary coordinates. An entry of a vector
may be negative. We first bound the size of each entry and then
bound the work needed to compare whole vectors.

\subsection{Why prices do not grow too large}

\begin{lemma}\label{lem:size}
In each coordinate, primary or auxiliary, twice every price, cut
length, height and event time is an integer of magnitude
$(n+2)^{O_d(1)}$ at every event.
\end{lemma}
\begin{proof}
For the coordinate being considered let $L\ge1$ be one plus the sum
of the absolute coordinates of all line costs and root labels
after padding. It is polynomial in $n+2$ for fixed $d$. Every
sender key $\gamma$ in \eqref{eq:key} has integral coordinate
bounded in magnitude by $L$. In every ring $W$ is integral and
bounded by $2L$, whence $s=-W/2$ is half-integral with magnitude
at most $L$.

Call a time at a collision or release a boundary for this argument.
At such a time,
\[
             2T=\gamma_i+\gamma_j
       \quad\text{or}\quad
             2T=2\gamma_d-W
\]
by \eqref{eq:expiry}. Hence $T$ at a boundary is half-integral
of magnitude at most $2L$, independently of the preceding history.
For an active plain unit the sending price is $\gamma-T$ and the
other price follows from their sum. For an active forward composite
$p_d=T-\gamma_r$ where $r$ is the parent sender, and in reverse
$p_d=\gamma_d-T$. In both cases $q=p_d+s$.

We claim that at the start and at all boundaries the individual
site prices and lengths are half-integral and bounded by $6L$.
Initially this is immediate. Between boundaries only roots and
active top units move, and their moving values satisfy the
preceding formulas. A unit that ceases to be active or top does
so at a boundary. All other frozen values keep their bound.
A new ring is born at zero length. An exchange flips signs of
used real prices and keeps the lengths. A renewed tip has price
$s+S_x$ from the old ring, where $S_x$ is a signed subset sum.
Equivalently, it is half the negative of the new $W$. The renewed
bud is $q-s_{\rm new}$. To see the bound without accumulating one
extra $L$ at each renewal, note that a frozen $q$ was last zero
or set by one of the two active formulas, so $|q|\le4L$ at a
boundary. This proves the claim by induction.

It remains to handle chains of discoveries. A site $j$ of an idle
unit has a height made from a frozen price minus at most $N$
frozen lengths. Even after an exposure by release, the component
data of an idle unit were last frozen at a boundary or at initialization.
At a discovery from $i$ we have $T=\gamma_i+h(j)$, half-integral
of magnitude $O(NL)$. The active formulas bound all current prices
and lengths by $O(NL)$ and summation gives the asserted polynomial
bound for heights. For a candidate sender--sender time the numerator
is $\gamma_i+\gamma_j$, so halving always leaves a half-integer.
The other candidates use only addition and subtraction of
half-integers. This reasoning is coordinatewise. Monotonicity in
lexicographic order alone would give no such bound on a lower
coordinate.
\end{proof}

\subsection{Few changes of the vectors that we store}\label{sec:reg}

A \emph{registered vector} is a stored vector of doubled
coordinates. A short expression is a linear combination of
a bounded number of registered vectors with bounded integer
coefficients and, when needed, a common denominator of two.
Comparison clears denominators first. A new vector may be
registered from any short expression whose result has integral
doubled coordinates. A reference to the new vector then costs one
term. We count the registrations, including ones that involve many
sites at once.

\begin{lemma}\label{lem:register}
One can perform all the price tests of a phase on short expressions
with $O(N)$ registrations, keeping $O(N)$ vectors at any time.
\end{lemma}
\begin{proof}
At the start of a phase register the physical prices and lengths,
and the top heights $h^0$ of \emph{all} old sites. Computing all
depths by one tree traversal takes one addition per tree edge.
Initially the input labels are coordinate vectors, and the primary
penalty and root offset are computed separately. At later starts
we retain the vectors from the preceding calculation as described
below. Register each new clock time once, using the winning
expression, and keep its identifier. There are $O(N)$ of these.

During a search a top height has slope $-1,0$ or $1$ as a
function of $T$. When a whole list of sites has a common shift
from the phase-start heights, store their heights as
\begin{equation}\label{eq:affine}
                h^0(i)+a+\lambda T
            \quad(\lambda\in\{-1,0,1\}).
\end{equation}
A simultaneous change from $\lambda$ to $\mu$ costs one
registration of $a+(\lambda-\mu)T$, and ordinary pointer changes.
A singleton or a newly created site can use its own intercept.
In particular a top bud and the length of its cut can be maintained
separately. The following details ensure the number of shifts
is linear, even when a large ring changes owner many times.

\begin{itemize}
\item Until an old composite is exposed, its internal prices and
lengths are unchanged. Any movement of an enclosing cut translates
the heights of its entire interior by the same amount. At exposure
give each direct child the inherited shift. An idle or reverse old
composite has just one interior shift. In reverse its interior
heights all rise together. Releasing it splits this list among
its direct children, costing a constant number of registrations
per child, including the new slopes for children on the route.
The same rule starts a newly reached unit.
\item A forward unit, once formed, is never released in this
phase. Its sending ports can keep different intercepts. If it
is included in a larger ring, all these senders keep sending
with unchanged intercepts. Its one bud can be handled singly.
A reverse unit that changes to forward or is included in a
ring has only one old list of receiving ports. Their common
change of slope costs one registration. The possible suppressed
site needs no further search tests while hidden. A plain line and
the two sites of a new gate take only constant work of this kind.
\item During a search the only changing physical prices are at
roots, active plain lines and active top buds. Record them and
the active lengths by singleton affine expressions, freezing them
when necessary. The number of starts, stops, inclusions and
exposures, counting all processed children, is linear by
Lemma~\ref{lem:count}. Repeated clearing does not change prices.
\end{itemize}

Thus every search test uses only a bounded number of terms.
During augmentation produce the local prices \eqref{eq:newprices}
from the current representative at the node, negate the necessary
prices, and compute the next depths and heights in two tree passes.
Each step creates a constant number of vectors per site or edge.
No test needs the explicit sum of a path of unbounded length.
For example the top tight table uses top heights, and the ring
rotation uses its recorded order and the field entries.
After preparing the new registers, discard the obsolete ones.
Keeping both generations during this pass changes the capacity
by only a constant factor.
\end{proof}

\subsection{Skipping blocks of equal digits}

Split the auxiliary coordinates into $O(b)$ consecutive blocks of
size at most $b$, most significant first. For each block $J$ and
registered pair $v_i,v_j$ keep the integer
\[
              G^J_{ij}=\sum_{a\in J} v_i(a)v_j(a).
\]
When the primary components tie, write the cleared difference
as $z=\sum_{i\in I}\alpha_i v_i$ with $|I|=O(1)$. Then
\begin{equation}\label{eq:gram}
        \sum_{i,j\in I}\alpha_i\alpha_j G^J_{ij}
                   =\sum_{a\in J} z(a)^2 .
\end{equation}
This calculation is over the \emph{integers}, also when the
matrix has characteristic two. A zero answer skips an entire
block. In the first nonzero block read digits explicitly until
the leading nonzero one determines the sign. If all blocks vanish
the prices agree. This costs $O(b)$ per test.

Registering a new vector costs $O(N)$ for the digits and
$O(Nb)$ for all new Gram entries. Use linearity for a new row
against the stored vectors and the same formula twice for the
diagonal. All divisions after clearing a denominator are exact.
The initial coordinate vectors have known inner products in
each block, so $O(N^2b)$ writes suffice to start. At subsequent
phase boundaries copy or retain the submatrices on the surviving
registers. Recomputing them from scratch by dense inner products
would exceed the desired bound.

\begin{proof}[Proof of Theorem~\ref{thm:word}]
The integers in \eqref{eq:gram}, their partial sums and all
registration intermediates are polynomially bounded by
Lemma~\ref{lem:size}. In \eqref{eq:affine} an intercept is a
difference of two heights and at most one time. All addresses
also have polynomial magnitude. A sufficiently large constant
times $\log_2(n+2)$ bits therefore suffices, including signs,
products and offsets. The table can use flat row-major addresses.
For fixed $F$ field operations and inversion of nonzero elements
use finite tables. Exact division by small powers of two uses
shifts of magnitudes with the sign restored.

Lemmas~\ref{lem:probes} and~\ref{lem:register} give
$O(N^2 b\log N)$ work for price comparisons and registrations.
Combining this with Proposition~\ref{prop:cost} and
Lemma~\ref{lem:kernel}, with $\eta=\eps/2$, and absorbing logarithms
gives the bound. Zero rows require only the empty selection.
The field tables are fixed when interpreting this as a flat
word RAM. We make no bit-cost assertion for fields of growing size.
\end{proof}
\section{Variants and scope of verification}\label{sec:scope}

\subsection{Independent pairs without a spanning requirement}

\begin{corollary}\label{cor:ind}
Under the respective hypotheses of Theorems~\ref{thm:arith}
and~\ref{thm:word}, the same asymptotic bounds apply to finding
a maximum-weight collection of jointly independent pairs.
\end{corollary}
\begin{proof}
Form $A\oplus A$. Give the first copy of each line cost $-w_e$
and the second cost zero. For each row $i$ add the line
$((e_i,0),(0,e_i))$ at zero cost. A feasible independent
collection can be repeated in the two copies. Take coordinate
vectors whose images form a basis of the quotient by the span
of its columns. Such a subset exists since the coordinate
vectors span. The corresponding added lines complete a paired
basis. Conversely, the original lines selected in the first
copy of any paired basis are independent and their weight
is the negative of the cost. The dimensions become $2m$ by
$2n+2m$, so both claims follow.
\end{proof}
The full-row-rank condition is a representation promise. If
redundant rows are supplied, an independent spanning set of rows
can first be extracted, with its own preprocessing cost.

\subsection{What the formal proofs establish}\label{sec:formal}

The two Lean~4 developments accompanying this paper prove
correctness and cost for executions of specified machines.
Their statements do not depend on a reader accepting the
informal data structure analysis above. Conversely, the proof
in Sections~\ref{sec:state}--\ref{sec:word} uses only ordinary
mathematics and the cited rectangular multiplication theorem.
See \href{https://github.com/tomabou/math/tree/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/weighted-linear-matroid-parity}{\texttt{tomabou/math}},
directory \texttt{weighted-linear-matroid-parity}. The Lean
files match the original project's revision
\path{0c5c9c4c16132c5a461b80d050204c52478350e8}.

\paragraph{Arithmetic machine.}
The entry file is \texttt{PortEpochWeightedParityMain.lean}. Its theorem
\path{WeightedLinearMatroidParity.timeBound} proves
\texttt{FiveMachine.Goal}. For each integer $k\ge1$ one program
and a constant $C_k$ work before the choice of field, price
structure, dimensions and legal input. The returned answer and
the instruction count $t$ of the same run satisfy correctness and
\[
                t^{2k}\le(C_k m)^{2k}n^{5k+2}.
\]
Taking roots gives $5/2+1/k$ in the column count. The program
reads its own input. The output predicate requires infeasibility
against every selection for a negative answer.

\paragraph{Word machine.}
In \texttt{WordCPUMain.lean}, the declaration
\href{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/weighted-linear-matroid-parity/word-ram/Lean/WordCPUMain.lean\#L19}{\texttt{deterministic\_word\_ram}} in namespace
\path{WordAudit.Clock.Agenda.Send.High.Grid} proves
\texttt{EpsilonUniform}. The integer-exponent version uses
\[
        t^{2k}\le (C_{k,d}\max(1,m))^{2k}\max(1,n)^{5k+1}.
\]
The machine starts from its input memory and empty work
storage. It charges control steps as well as field and integer
operations. Its ordinary index and price widths are logarithmic.
The formal program is uniform in the finite field, with a
separate field encoding and primitives. Fixing the field gives
the ordinary logarithmic-word interpretation. On a flat RAM,
a bank number and a fixed number of logarithmic indices fit in
one suitably enlarged word. A formal exact quotient can be
implemented by binary long division in $O(\log(n+2))$ steps.
As in Section~\ref{sec:word}, such a simulation cost is absorbed
by using a smaller positive exponent allowance.

\paragraph{Relation between the constructions.}
The formal programs use a pair consisting of a coordinate
column and a zero column for each initial root, and specialize
the first augmentation. Here we omit the unusable zero columns
and apply the same search from the start. The formal exchange
installs copies for a block pivot and normalizes the gates.
Section~\ref{sec:renew} gives a local, child-first construction
using the freedom to introduce new indices outside the current
test minor. The word proof here uses vector labels directly.
The formal program compares bounded combinations representing
radix-$32$ labels. The formal rectangular kernel uses the
integral coefficient witness of~\cite{OAI}, which can be
interpreted over any input field. The verification concerns
the two machine statements above. The ring presentation, the
flat-machine interpretation and Corollary~\ref{cor:ind} are
mathematical arguments in this paper. No equivalence of individual
instruction traces is needed or claimed.

\paragraph{Reproducing the examples.}
The accompanying directory \texttt{reference} contains a small
prime-field implementation of Sections~\ref{sec:state}--\ref{sec:renew}.
The script \texttt{parity.py} prints the events of the four-pair
example in Section~\ref{sec:overview}. On that instance and three
others, including the release with cancellation,
\texttt{minors.py} tests \eqref{eq:minor} at search states by
enumerating every size-$m$ subset of the current real columns.
The script \texttt{check.py} compares solutions with enumeration
of whole pairs. These checks use direct scans and unbounded
integers. They test the search on finite examples and do not
measure the asymptotic running time.

\paragraph{Methodology.}
The original arithmetic algorithm and its Lean proof were
developed with AI assistance. OpenAI Codex was used to examine
the two formal developments and related literature, develop and
check the mathematical arguments in this exposition, draft the
English and Japanese texts, write and run the example checks,
and rebuild and replay both Lean projects for the original version.
OpenAI Codex also assisted with the editorial revision of the abstracts.
The formal checks
apply to the Lean statements specified above.
\begingroup
\small
\phantomsection\pdfbookmark[1]{\refname}{refs}

\endgroup
\end{document}